\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage[bookmarksnumbered]{hyperref}
\definecolor{pine}{HTML}{075F59}
\definecolor{ink}{HTML}{193451}
\definecolor{stone}{HTML}{506479}
\hypersetup{colorlinks=true,linkcolor=pine,citecolor=pine,urlcolor=pine,
pdftitle={Induced subgraphs and defective colourings after edge deletion in random graphs},pdfauthor={Hongyu Wang and Hongtai Chen}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Ac}{\mathcal A}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\loc}{\mathsf L}

\newcommand{\ph}{\varphi}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\allowdisplaybreaks[1]
\newcommand{\KL}{\mathcal D}
\newcommand{\cost}{\mathcal I}
\newcommand{\Gl}{\mathrm{av}}
\newcommand{\Lo}{\mathrm{max}}
\newcommand{\mix}{\mathrm{mix}}
\numberwithin{equation}{section}
\newcommand{\paperAuthors}{Hongyu Wang \qquad Hongtai Chen}
\newcommand{\clean}{\mathcal R}
\newcommand{\mg}{\mathcal G}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Induced subgraphs and defective colourings\\[3pt]
after edge deletion in random graphs\par}
\vspace{11pt}
{\large\paperAuthors\par}
\end{center}

\begin{abstract}
We ask when a single spanning subgraph of $G(n,p)$ can avoid a fixed
family of graphs while containing an induced copy of every target in
every sufficiently large vertex set. Under the vertex Ramsey block
condition, a sublinear set size and a prescribed maximum degree bound
$w$ are attainable with high probability exactly when $np^{d_1}$ and
$w$ both tend to infinity, where $d_1$ is the largest one-density
of the targets. A local deletion estimate controls losses in all
sets simultaneously. For the target $K_{3,3}\sqcup C_7$ we obtain a
sharp threshold in one range and show that forbidding five-cycles
forces a larger scale in another.

For an edge as target, the obstruction is a set that can be made
independent within a deletion budget. We determine the maximum size of
such a set and the average class size in an optimal defective colouring
to additive error $o(1/p)$ when $p=o(1)$, $np\to\infty$ and each budget, measured
per vertex, is asymptotic to a positive multiple of $\log(np)$. The two sizes differ by an explicit multiple of
$1/p$. These estimates hold simultaneously after erasing any maximal
edge-disjoint family of cycles of length at most $g$ whenever $(np)^{g-1}\log(np)=o(n)$.
\end{abstract}

\section{Introduction}

Can we erase edges of a random graph so that no triangle or five-cycle
remains, yet every $s$ vertices contain an induced $K_{3,3}$ and an
induced seven-cycle with no edges between them? The erasures may depend
on the entire graph. They must be chosen once, before the set of $s$
vertices is specified. Even if we can do this, how many more edges
would we need to erase to destroy the conclusion on just one set?
How much would it cost to do so on every class of a partition?

\subsection{A criterion for a prescribed host}

All graphs are finite and simple. Let $\F$ be a fixed nonempty finite
family of targets, each with at least one edge, and let $\HH$ be a
fixed finite family of forbidden graphs. Forbidden copies are ordinary
subgraphs. Write $v(J)$ and $e(J)$ for the order and size of $J$.
We sample the binomial graph $G_{n,p}$ on $[n]$ and seek a spanning
subgraph $G$. For $0<p<1$ even the complete host has positive probability.
We ask for success with probability tending to one (whp). All logarithms
are natural unless a base is indicated.

There is an obstruction even in a complete host. If we forbid a path
on three vertices, the edges left form a matching and some half of
the vertices span no edge. Each of the two blocks of the forbidden
path is itself the target edge. In general, a \emph{block} means a
maximal $2$-connected subgraph of order at least three, or a bridge
with its endpoints. Call $(\HH,\F)$ \emph{compatible} if each forbidden
graph has a block that embeds as an ordinary subgraph in no target.

The block condition has a history in vertex Ramsey theory.
Ne\v{s}et\v{r}il and R\"odl~\cite[Theorem~1]{NR} constructed graphs
avoiding prescribed $2$-connected graphs in which every colouring
with a fixed number of colours yields a monochromatic induced copy.
Diskin, Hoshen, Krivelevich and Zhukovskii~\cite[Theorems~1.1 and 1.2]{DHKZ}
give the block criterion for the single-target problem with arbitrarily
many colours. Their Theorem~2.1 forces a copy in every set of
$\lfloor n^{1-\delta}\rfloor$ vertices for some $\delta>0$. They discuss
induced copies after that theorem, finite families in Remark~1, and a
binomial host with $p=n^{-2/v(F)+\delta}$ in Remark~2.

For which $p$ can we force copies on some sublinear scale?
For example, a four-cycle needs four edges on four vertices.
At $p=O(n^{-3/4})$ there are only $O(n)$ such cycles whp, so a
linear set can avoid all of them. The exponent $-3/4$ already suffices
with any diverging multiplier, even with a slowly growing bound on
the maximum degree of the output. For a general target the relevant
obstruction comes from its densest subgraph in the following sense.
Put
\[
 d_1=\max_{F\in\F}m_1(F),\qquad
 m_1(F)=\max_{\substack{J\subseteq F\\e(J)>0}}\frac{e(J)}{v(J)-1}.
\]
This parameter occurs already in the ordinary random vertex Ramsey
problem for a fixed number of at least three colours~\cite{LRV}.

\begin{thm}[Spanning deletion criterion]\label{co:criterion}
Let $p=p(n)\in[0,1]$ and let $w=w(n)\ge0$. There is a deterministic
integer sequence $s=o(n)$ such that whp $G_{n,p}$ has an
$\HH$-free spanning subgraph $G$ with $\Delta(G)\le w$ in which every
set of at least $s$ vertices contains an induced copy of each $F\in\F$
if and only if
\[
       (\HH,\F)\ \text{is compatible},\qquad
       np^{d_1}\longrightarrow\infty,\qquad w\longrightarrow\infty.
\]
The criterion is unchanged if, for fixed $\kappa,\beta\ge0$, each set
of $s$ vertices must retain all the targets after the deletion of up to
$\lfloor\kappa s\log(n/s)\rfloor$ edges and any further graph of
maximum degree at most $\lfloor\beta\log(n/s)\rfloor$.
\end{thm}

For $C_4$ this applies, for instance, with $\HH=\{C_3,C_5\}$.
For a strictly one-balanced target, where only the entire graph
attains the one-density, Burghart et al.~\cite[Theorem~1.6]{BHKMP}
couple independent copies with a binomial host near this scale. We use
a different thinning probability on each block type. This accommodates
unbalanced targets and allows us to prescribe $s$ in
Theorem~\ref{th:main}. Its converse uses a local restriction on all
small $2$-connected subgraphs. With only a few forbidden graphs the
cost of that restriction can be substantial, as we will see for
$K_{3,3}\sqcup C_7$ in Theorem~\ref{th:fs}.

\subsection{From an induced edge to a partition}

When the target is an edge, failure on a set means that all its
edges can be erased. With a deletion degree bound $t$ this is exactly
a set inducing maximum degree at most $t$. If we allow $t/2$ deletions
per vertex on average, it is a set inducing average degree at most $t$.
For a graph $J$, let $\alpha_{\Lo}(J)$ and $\alpha_{\Gl}(J)$ denote
the two maximum orders. Write $\chi_\Lo(J)$ for the least number of
colours with at most $t$ same-colour neighbours at each vertex, and
$\chi_\Gl(J)$ for the least number with at most $v(J)t/2$
monochromatic edges in total. The latter budget can be spent unevenly.
These are the ordinary chromatic numbers minimized over the
corresponding edge deletions.

Let $\clean_g(G)$ consist of all graphs obtained from $G$ by taking
a maximal family of edge-disjoint cycles of lengths $3$ through $g$
and erasing their edges. Every such graph has girth greater than $g$.
We include $g=2$, giving just $G$ itself. Kang and McDiarmid~\cite[Lemmas~12 and 13]{KM} determined a lower
bound on the local chromatic number of the host. They ask about
tightness in the sparse range, a question taken up again
in~\cite[pp.~16--17]{KMres}. We obtain the matching upper bound and
quantify the difference between one set and a partition even after
these deletions.

\begin{thm}[A set and a partition]\label{th:gap}
Suppose $p=o(1)$, $d=np\to\infty$, $L=\log d$, and
$t$ is an integer with $t/L\to\sigma\in(0,\infty)$. Let $g=g(n)\ge2$ be a deterministic integer
with $d^{g-1}L=o(n)$ if $g\ge3$. Let $c_\sigma>\sigma$ solve
\[
                  c_\sigma-\sigma+\sigma\log(\sigma/c_\sigma)=2.
\]
With high probability the following estimates hold uniformly over
$J\in\clean_g(G_{n,p})\cup\{G_{n,p}\}$ and $j\in\{\Lo,\Gl\}$:
\begin{align}
 p\,\alpha_j(J)\sim pn/\chi_j(J)&\sim c_\sigma L, \nonumber\\
 p\left(\alpha_j(J)-\frac{n}{\chi_j(J)}\right)
     &=\frac{2}{1-\sigma/c_\sigma}+o(1),\label{eq:separation}\\
 \frac{p}{\log L}\left(\frac{n}{\chi_\Gl(J)}-\frac{n}{\chi_\Lo(J)}\right)
     &=\frac{1}{1-\sigma/c_\sigma}+o(1).\label{eq:rules}
\end{align}
The last formula also holds with $\alpha_\Gl(J)-\alpha_\Lo(J)$
in place of the difference of average class sizes.
\end{thm}

For instance, take $g=5$, $p=n^{-4/5}$ and $t=\lfloor\log(np)\rfloor$.
The output has neither triangles nor five-cycles. For either rule
the gap in~\eqref{eq:separation} is asymptotic to
$2n^{4/5}/(1-1/c_1)$. The cost of switching from a global to a
local constraint is larger by a factor asymptotic to
$\tfrac12\log\log(np)$. One can also take $d=\log n$ and
$g=\lfloor(1-\eps)\log n/\log\log n\rfloor$ for fixed $0<\eps<1$.
Indeed $d^{g-1}L/n\le n^{-\eps}L/d\to0$.
Section~\ref{sec:defects} gives the individual
locations, the number of admissible colourings and the effect of
mixing the two budgets.

\subsection{How deletion and overlap enter the proof}

For $g\ge3$, a global count of short cycles can be too large to say anything about
a single colour class. For a fixed set of $m$ vertices, only cycles
meeting one of its pairs matter. The logarithmic cost of allowing
their deletion in a decreasing event is at most
\[
             O(m^2p\,d^{g-1}/n)=o(m)
             \qquad (mp\asymp\log d).
\]
This estimate holds even when the cycles are chosen after seeing the
whole graph. For unequal colour classes we will keep a negative term
in the likelihood ratio to absorb the extra pairs. The same principle
controls deleted copies of larger targets by counting a copy together
with a configuration that certifies its loss.

The reverse question asks for a set on which a low count can actually
occur. Two proposed sets may share a fraction $u$ of their potential
copies. The relevant fraction of the exponential cost recovered by
this overlap is at most $2u/(1+u)$. Lemma~\ref{le:overlap} gives
the same estimate for ordinary edges and for overlapping graph copies.
When two colour classes almost coincide, a degree bound supplies a
stronger estimate. Keeping this last correction is what distinguishes
one set from a whole partition at the precision of~\eqref{eq:separation}.

\section{Local estimates for deletion and overlap}\label{sec:tools}

\subsection{How much can erasing a configuration change a test?}

Let $X$ be a random subset of a finite set $E$ with independent
inclusion probabilities $p_e<1$. Let $\mathcal C$ be a family of
nonempty subsets of $E$. For $T\subseteq E$ put
\[
 \Lambda(T)=\sum_{\substack{C\in\mathcal C\\C\cap T\ne\varnothing}}
          \prod_{e\in C}p_e\prod_{e\in C\cap T}(1-p_e)^{-1}.
\]
A packing is a disjoint subfamily $\mathcal P$ of $\mathcal C$,
and is present if $U(\mathcal P)=\bigcup_{C\in\mathcal P}C\subseteq X$.

\begin{lem}[Local deletion]\label{le:local}
For any $\mathcal E\subseteq 2^T$,
\[
 \PP\big(\exists\text{ present packing }\mathcal P:
             (X\setminus U(\mathcal P))\cap T\in\mathcal E\big)
 \le \exp(\Lambda(T))\,\PP(X\cap T\in\mathcal E).
\]
\end{lem}
\begin{proof}
Drop the packing members missing $T$. For a deterministic remaining
packing with union $U$, put $R=U\cap T$. Its contribution is
\[
 \left(\prod_{e\in U}p_e\right)
       \PP(X\cap T\in\mathcal E\mid X\cap R=\varnothing).
\]
Indeed the test after erasure reads only the untouched coordinates
and zeros on $R$. Bound the conditional probability by the original
probability divided by $\prod_{e\in R}(1-p_e)$. By disjointness the
resulting factor is the product of the summands of $\Lambda(T)$.
For $j$ members, sum over ordered lists, divide by $j!$, then drop
disjointness in the sum of products. Summing $\Lambda(T)^j/j!$
proves the bound.
\end{proof}

\begin{cor}[Short cycles]\label{co:clean}
Let $d=np\to\infty$, $p=o(1)$, $L=\log d$, and let $g=g(n)\ge3$
be integral with $d^{g-1}L=o(n)$. For every set $T$ of potential edges
and any event $\mathcal E$ on $T$, there is a common
$\xi_n=O(d^{g-1}/n)=o(1/L)$ such that
\[
 \PP(\exists J\in\clean_g(G_{n,p}):E(J)\cap T\in\mathcal E)
 \le \exp(\xi_n p|T|)\,\PP(E(G_{n,p})\cap T\in\mathcal E).
\]
\end{cor}
\begin{proof}
Use all cycles of lengths $3$ through $g$ in Lemma~\ref{le:local}.
There are at most $n^{i-2}$ cycles of length $i$ through a fixed
edge. As $p\le n^{-1/2}$ eventually and $g\le1+\log n/\log d$,
we have $(1-p)^{-g}=1+o(1)$. Hence
\[
 \Lambda(T)\le |T|(1-p)^{-g}\sum_{i=3}^g n^{i-2}p^i
       \le (1+o(1))|T|p\,d^{g-1}/n .
\]
Maximality is used only to guarantee the girth of the result.
\end{proof}

\subsection{Packing copies and certifying losses}

For a family of events of total probability $W$, each determined by a
specified set of independent coordinates, the probability that $j\ge1$
occur with pairwise disjoint determining sets is at most
\begin{equation}\label{eq:fs-fact}
                 W^j/j!\le(\ee W/j)^j .
\end{equation}
This follows by the ordered-list argument above. For the indicators
$I_i$ of conjunctions of successful independent Bernoulli trials let
$p_i=\EE I_i$, and let $\Delta_*$ sum $\EE I_iI_j$ over ordered
distinct pairs with a common trial. Harris's and Janson's inequalities
\cite{JLR} give, for $0\le z_i\le1$,
\begin{equation}\label{eq:fs-pgf}
 \prod_i(1-(1-z_i)p_i)\le \EE\prod_i z_i^{I_i}
 \le \exp\left(-\sum_i(1-z_i)p_i+\Delta_*/2\right).
\end{equation}
Indeed the expectation is the probability of no success if each
event also requires a private mark of probability $1-z_i$.

Assign each candidate $i$ a nonempty resource set $S_i$ containing its trials.
Resources may include extra symbols. For a graph copy, for instance,
we can reserve all vertex pairs of the support while testing only
edges. A packing now means candidates with disjoint resource sets.
Let $\ph(x)=1-x+x\log x$ with $\ph(0)=1$.

\begin{lem}[Packing and loss]\label{le:loss}
Consider a fixed list of candidates of total weight $\mu=\sum_i p_i>0$.
Suppose $|S_i|\le b_0$ and $\max_e\sum_{i:e\in S_i}p_i\le a_0$.
\begin{enumerate}[label=(\roman*)]
\item For the maximum size $M$ of a packing of successes and an integer
$0\le T<\mu$,
\[
 \PP(M\le T)\le
 \exp\{-\mu\ph(T/\mu)+b_0 a_0 T+\Delta_*/2\}.
\]
\item Fix a list of obstructions, each an event $D$ with at most $b_1$
resources including all its trials. Specify which pairs $(i,D)$ are
allowed, always requiring a shared resource. Write
$W=\sum_{(i,D)}\PP(I_i=1,\ D)$ over allowed pairs. The probability
that some packing of successes has at least $l$ members paired to
realised obstructions in some disjoint packing of obstructions is at
most $W^h/h!$, where $h=\lceil l/(2b_1+1)\rceil$. A single obstruction
may be assigned to several members.
\end{enumerate}
\end{lem}
\begin{proof}
For (i), sum over deterministic packings of size $j\le T$, asking
that each be maximal among successes. Candidates excluded by their
resources have total weight at most $jb_0a_0$. The remaining candidates
use none of the packing's trials. By~\eqref{eq:fs-pgf} their failure
probability is at most $\exp(-\mu+Tb_0a_0+\Delta_*/2)$. The sum of
packing weights is at most $\mu^j/j!$. Use
$\ee^{-\mu}\sum_{j\le T}\mu^j/j!\le \exp(-\mu\ph(T/\mu))$,
by the exponential moment bound for a Poisson variable.

For (ii), take $l$ lost members, called anchors, and assign one
responsible obstruction to each. Draw an arc $i\to j$ for $i\ne j$
if the obstruction of $i$ uses a resource of $j$. The outdegree is at
most $b_1$. Every induced subgraph of the underlying graph has average
degree at most $2b_1$, so there is an independent set of size at least
$h$. Its assigned obstructions are distinct, since a common assignment
would give opposite arcs. The resulting $h$ pairs have disjoint resource
unions. Apply~\eqref{eq:fs-fact} to the fixed list of all allowed pairs.
\end{proof}

\subsection{A common overlap estimate}

\begin{lem}[Two lower tails]\label{le:overlap}
Let $X_1,X_2$ be nonnegative counts. Suppose for $v\ge0$ that
\[
 \log\EE\exp(-v(X_1+X_2))
   \le M[2(1-u)\psi(v)+u\psi(2v)]+E_0
\]
with $M>0$, $0\le u\le1$ and $\psi(v)/v$ concave on $(0,\infty)$.
For any $z>0$ put $R=-zT-M\psi(z)$. Then
\[
 \PP(X_1\le T,\ X_2\le T)
       \le\exp\{-2R/(1+u)+E_0\}.
\]
\end{lem}
\begin{proof}
Take $v=z/(1+u)$. Concavity at $v,2v$ with weights $1-u,u$
bounds the bracket by $2\psi(z)/(1+u)$. Apply Markov's inequality.
\end{proof}

Both $\psi(v)=\ee^{-v}-1$ and $\psi(v)=\log(1-p+p\ee^{-v})$ for
$p\le1/2$ qualify. Indeed $\psi(0)=0$ and $\psi'''\le0$, so
$\psi(v)/v=\int_0^1\psi'(av)\,\dd a$ is concave. When the one-set
probability is at least $\exp(-R-E_1)$, the log second moment ratio
for this overlap is thus at most
\begin{equation}\label{eq:recovery}
                f(u)R+E_0+2E_1,\qquad f(u)=2u/(1+u).
\end{equation}
The inequality $f(x^2)<x$ for $0<x<1$ gives slack away from the
endpoints. We will treat very small and nearly full overlaps separately.

\section{Induced copies on all large sets}\label{sec:construct}

Assume $s\to\infty$ and $r=n/s\to\infty$. A graph has property
$\Ac(s,k,a)$ if, on every set of $s$ vertices, after deleting at most
$k$ edges and a further graph of maximum degree at most $a$, there is
an induced copy of each member of $\F$. The budgets $k,a$ are
nonnegative integers. We use the local restriction
\[
 \loc_g(\F):\quad
 \text{every $2$-connected subgraph on at most $g$ vertices embeds in a target.}
\]
This excludes every compatible forbidden graph of order at most $g$.
Write $\B$ for the set of isomorphism types of blocks of the targets,
$b_B=v(B)$, $b=\max_B b_B$ and $g_0=\max(4,2b-2)$. Put
\begin{equation}\label{eq:params}
\begin{aligned}
 H&=\log r+a+k/s,\qquad D_B=r^{b_B-1}H,\qquad D=\max_{B\in\B}D_B,\\
 P&=\max_{B\in\B}\ \max_{J\subseteq B,\ e(J)>0}
                \left(\frac{D_B}{n^{v(J)-1}}\right)^{1/e(J)}.
\end{aligned}
\end{equation}

\begin{thm}[Prescribed set size]\label{th:main}
For fixed $g\ge4$ there are constants $c,C>0$ depending only on
$\F,g$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item If $D^{g-1}=o(n)$ and $p\ge CP$, then whp some spanning
$G\subseteq G_{n,p}$ satisfies $\loc_g(\F)$, $\Delta(G)\le CD$ and
$\Ac(s,k,a)$. In fact, on every $s$-set, given up to $sH$ unordered
pairs, each target has an induced copy whose vertex set contains
none of the specified pairs.
\item If $g\ge g_0$, every graph on $n$ vertices satisfying
$\loc_g(\F)$ and $\Ac(s,k,a)$ has average degree at least $cD$.
For $p\le cP$ whp there is no such spanning subgraph of $G_{n,p}$.
\end{enumerate}
\end{thm}

Thus even toggling $sH$ pairs inside the test set preserves copies,
though adding edges could violate the forbidden-subgraph condition.
The bound $P$ reflects the need for many copies of each block within
a set and the cost of producing its densest parts in the host.

For example, take $\F=\{C_4\}$, $g=6$, $s=\lceil n^{19/20}\rceil$
and $k=a=0$. Then $D\asymp n^{3/20}\log n$ and $D^5=o(n)$.
Every proper subgraph of the four-cycle is a forest, contributing
at most $D/n$ to $P$. The whole cycle contributes
\[
             P=(D/n^3)^{1/4}\asymp n^{-57/80}(\log n)^{1/4}.
\]
Thus this is the host scale up to constant factors for forcing an
induced square on every $s$ vertices subject to $\loc_6(\F)$.
In particular, triangles and five-cycles are absent.
In particular, $D_B$ depends on the order of the entire block even
when a proper subgraph determines the inner maximum.

\subsection{Thinning labelled blocks}

\begin{proof}[Proof of Theorem~\ref{th:main}(i)]
We give the estimates with constants to be chosen in a fixed order.
Write
\[
            \rho_B=\min_{J\subseteq B,\ e(J)>0} n^{v(J)-1}p^{e(J)} .
\]
Take a large constant $A$ and assume $\rho_B\ge K A D_B$ for every type,
where $K$ will be a sufficiently large constant depending only on $\F$.
This follows from $p\ge CP$ on choosing $C$ sufficiently large. For each
injection of the vertices of $B$ into $[n]$ we require the edges of $B$
and a private mark of probability
\[
           \theta_B=\frac{A D_B}{n^{b_B-1}p^{e(B)}}\le 1/K .
\]
Distinct injections are now distinct candidates, even if they have
identical edge sets. The \emph{resources} of a candidate are its mark
and all unordered pairs in its support. Only required edges and the
mark are tested for success. Disjoint resources give independence.

Conditional on the success of one or two specified candidates, consider
a different candidate of type $B$ with $i\ge2$ vertices in the union
of their supports and $j$ of its required edges already required. For
each overlap pattern the conditional expected number of such candidates
is at most
\begin{equation}\label{eq:cond}
 O(n^{b_B-i}\theta_Bp^{e(B)-j})
       =O\left(\frac{A D_B}{n^{i-1}p^j}\right)=O(1/K).
\end{equation}
For $j>0$ the denominator is at least $\rho_B$. For $j=0$ use
$\rho_B\le np\le n$. The constants are independent of $A$ and $K$.

Call two distinct successful candidates meeting in at least two vertices
a conflicting pair. Select any maximal family of conflicting pairs for
which the \emph{unions} of the resources within different pairs are
disjoint. From now on keep only successful candidates. Remove every
one sharing a resource with a selected pair. The candidates left are
linear by maximality.

Fix $L_0$ a sufficiently large integer depending only on $\F$ and
put $t=\lfloor s/L_0\rfloor$. Fix a $t$-set $X$ and a type $B$.
Before the removals, candidates in $X$ of this type have total weight
\[
 \mu=(t)_{b_B} A D_B/n^{b_B-1}
       \sim A L_0^{-b_B}sH ,
\]
where $(t)_j=t(t-1)\cdots(t-j+1)$. The total weight of all candidates
through a fixed vertex pair is $O(AD/n)=o(1)$, and that through a
vertex is $O(AD)$. Each private mark appears only once. In
Lemma~\ref{le:loss}(i) we have $a_0=o(1)$ and
$\Delta_*=O(\mu/K)$ by~\eqref{eq:cond}. For $K$ large enough, a
packing of at least $\mu/2$ successful candidates exists except with
probability $\exp(-\Omega(\mu))$.

For the loss estimate take as obstructions all conflicting pairs
of candidates anywhere in the host. Allow a pair to be assigned to
an anchor in $X$ when their resources meet. Conditional on a successful
anchor, if it belongs to the conflict, the other copy costs $O(1/K)$
by~\eqref{eq:cond}. Otherwise expose first a copy meeting the anchor
in two or more vertices and then its partner, at total cost $O(1/K^2)$.
Thus $W=O(\mu/K)$ in Lemma~\ref{le:loss}(ii). Increasing $K$, the
probability of losing at least $\mu/8$ members of any such packing
is $\exp(-\Omega(\mu))$.

\paragraph{Erasing short cycles of blocks.}
The surviving supports are linear, meaning that the supports of any
two distinct members intersect in at most one vertex. Form their
bipartite incidence graph on members and vertices. A Berge cycle of
length $j$ means a cycle of length $2j$ in this incidence graph.
Select a maximal family of member-disjoint Berge cycles of lengths
$3$ through $g$ and remove their members. The selected cycles have
disjoint resources because the system is linear.

Use as possible obstructions all such individual cycles on linear tuples
of candidates, testing only success. A deleted anchor must be a member
of its assigned cycle. Fix the two connecting vertices on the anchor.
The remaining path of $l\le g-1$ members between them has total
extension weight at most
\[
               n^{l-1}(C_1 AD/n)^l=O_{\F,g,A}(D^l/n)=o(1).
\]
Indeed on linear tuples weights multiply, and we may drop the
linearity restriction in the sum of products. This gives $W=o(\mu)$.
Lemma~\ref{le:loss}(ii) bounds the probability of another $\mu/8$
loss by $\exp(-\omega(\mu))$. Both applications counted all possible
witnesses before any choices were made. For any fixed $M_0$ we may
now choose $A$ large enough that whp every $t$-set retains at least
$M_0sH$ members of every type, since $\log\binom nt=O(s\log r)$.
The constant in the first exponential bound is independent of $A$.

\paragraph{The graph supplied by the blocks.}
Keep precisely the required edges of the remaining members. Each
member is induced by linearity. Every cycle of length at most $g$
lies in a single member. Otherwise compress each cyclic run of edges
from a single member. The resulting nonempty closed walk in the
incidence graph has length at most $2g$ and no immediate reversal,
contrary to girth greater than $2g$. In a $2$-connected graph any
two edges lie on a common cycle, by subdividing the two edges and
applying Menger's theorem. Thus $\loc_g(\F)$ holds.

By~\eqref{eq:fs-fact} the probability that more than $C_2D$ surviving
members meet a given vertex is at most $\exp(-\Omega(D))$ for $C_2$
sufficiently large, since such members have disjoint resources.
The expected number of exceptional vertices is $o(s)$ as
$D\ge r\log r$. Isolate all of them, whp only $o(s)$ vertices.
On the remaining vertices the degree is $O(D)=o(t)$, since
$rD\le D^2=o(n)$. All the preceding assertions about members on
$t$-sets hold on sets avoiding the isolated vertices.

\paragraph{Assembling the targets.}
Fix $X$ of order $s$ and a set
$P_0\subseteq\binom X2$ of at most $sH$ pairs. We will avoid $P_0$ on
the \emph{whole} vertex set of a copy, whether or not the pairs are edges.
Put $f=\max_{F\in\F} v(F)$. A single vertex needs just one available
point. We will inductively find each partial target in every available
subset (avoiding the isolated vertices) of $X$ of size at least $C't$, with $C'$ a constant that increases
at each step.

Suppose a block $B$ is to meet a partial target at one specified vertex.
In a set of size $(C'+f)t$ greedily find $t$ disjoint copies of the
partial target avoiding $P_0$. Denote their vertex sets by $Y_i$ and
the specified vertices by $x_i$. Consider the candidates of type $B$
in $Z=\{x_1,\ldots,x_t\}$ with the appropriate role assigned to the
attachment vertex. Every labelled candidate has one such vertex, say
$x_i$. Its only intersection with $Y_i$ is $x_i$.

A candidate $U$ may fail because a vertex $z$ of $U$ other than $x_i$
is adjacent to some $y\in Y_i\setminus\{x_i\}$. The edge $zy$ belongs
to a different candidate $V$. In the incidence graph we have a simple
path
\[
                         x_i,\ U,\ z,\ V,\ y .
\]
For each fixed $x_i,y$ there is at most one such path, since two
different simple paths would give a cycle of length at most eight.
Thus at most $ft$ candidates are blocked by extra edges. Linearity
excludes at most $|P_0|$ candidates whose supports contain a forbidden
pair. A forbidden pair from $y\in Y_i\setminus\{x_i\}$ to $z\in Z$
excludes at most one further choice, since $y$ determines $i$ and
$x_i,z$ determine at most one candidate. All other pairs internal to
$Y_i$ were handled by induction. Taking $M_0>f+3$ leaves a valid choice.
This constructs each connected component by following its block tree.

To take a disjoint union of two already constructed graphs, reserve
disjoint regions of sizes $(C'_1+f)t$ and $(C'_2+f)t$. Take $t$
disjoint copies in each region. Among the $t^2$ choices of a pair,
at most $O(ftD)+|P_0|=o(t^2)$ are blocked by a cross-edge or a
forbidden pair. This argument also accommodates isolated vertices.
All constants $C'$ obtained by these finite recursions depend only on
$\F$. Choose $L_0$ larger than twice their maximum. This leaves room for
the exceptional vertices and proves the stronger pair-avoidance assertion.
Adjusting $C$ in the theorem to cover the cleaning and degree constants
completes the upper bound.

\end{proof}

\subsection{Why the order bounds are necessary}\label{sec:necessity}

\begin{proof}[Proof of Theorem~\ref{th:main}(ii)]
Let $G$ satisfy $\loc_g(\F)$ and $\Ac(s,k,a)$. A maximal
$2$-connected subgraph of order at most $b$, or an edge in no such
subgraph, will be called a piece in this section. Maximality is among
subgraphs of order at most $b$. The pieces cover the edges and any two
meet in at most one vertex. Indeed, if two $2$-connected pieces share
two vertices, their union is $2$-connected of order at most
$2b-2$. By the local condition it embeds in a target, hence in a
single block, and has order at most $b$. This contradicts maximality.
The assertion for a single-edge piece is immediate.

For $B\in\B$ let $\mathcal L_B$ be the $b_B$-uniform hypergraph whose
edges are the distinct supports of ordinary $B$-copies in $G$.
Every such copy lies in a piece. Thus a pair of vertices lies in at
most $\binom{b}{b_B}$ supports. Write $m_B=|E(\mathcal L_B)|$. We claim

\begin{equation}\label{eq:support}
                  m_B=\Omega_{\F}(nD_B)\qquad (B\in\B).
\end{equation}
We first obtain the factor $\log r$. Put $u=b_B$ and $x=m_B/n$.
Every independent set of $\mathcal L_B$ has size less than $s$,
since a target containing $B$ is required. Consequently $x\to\infty$:
otherwise sampling at a small constant rate and removing one vertex
per surviving edge gives a linear independent set.

Suppose $u\ge3$. We use the theorem of Duke, Lefmann and R\"odl~\cite{DLR}:
a linear $u$-uniform hypergraph on $N$ vertices of average degree at
most $d'\to\infty$ has independence number at least
$c_u N(\log d'/d')^{1/(u-1)}$. This formulation with an upper bound
on the degree follows by monotonicity for large degrees and elementary
sampling at bounded degrees.

Here is the reduction from bounded pair degree. Choose
$1/u<\gamma<1/(u-1)$ and sample vertices at rate $v=x^{-\gamma}$.
There are $O(nx)$ pairs of different hyperedges intersecting in at
least two vertices. The expected number of surviving pairs is
$O(nxv^{u+1})=o(nv)$. The expected number of edges is $nxv^u$.
Also $x=O(n)$ by bounded pair degree, so $nv\to\infty$. By concentration
of the sampled order and Markov's inequality there is a sample with
$\Omega(nv)$ vertices, $O(nxv^u)$ edges and $o(nv)$ intersecting pairs
of the indicated kind. Delete a vertex from each such pair. The
remaining induced hypergraph is linear, with average degree at most
$O(xv^{u-1})$. This bound is a positive power of $x$. Hence
\[
    s\ge c n v\left(\frac{\log x}{xv^{u-1}}\right)^{1/(u-1)}
        =c n\left(\frac{\log x}{x}\right)^{1/(u-1)}.
\]
In particular $x=\Omega(r^{u-1}\log r)$, first using $\log x\ge1$
and then $\log x=\Omega(\log r)$.

If $u=2$ and some larger type is present, the bound for that type
already implies $e(G)=\Omega(n r\log r)$ by bounded pair degree.
If $b=2$, $G$ is triangle-free. Remove vertices of degree greater than
$4x$, keeping at least half the vertices. In the remaining graph of
maximum degree at most $d'=\lceil4x\rceil$, choose an independent set
$I$ uniformly at random. At a vertex $v_0$, condition on $I$ outside
its closed neighbourhood. If $j$ neighbours are available, they are
independent, so the conditional probability of choosing $v_0$ is
$1/(1+2^j)$ and the conditional mean of $|I\cap N(v_0)|$ is
$j2^{j-1}/(1+2^j)$. The first quantity times $d'$ plus the second is
$\Omega(\log d')$, by splitting at $j=(\log_2 d')/2$. Summing over
vertices gives $\EE |I|=\Omega(n\log x/x)$, as needed.

For the budget terms choose $2s$ vertices with at most
$O(m_B(s/n)^u)$ supports, by averaging. Discard the $s$ vertices of
highest support degree inside this sample. The remaining $s$ vertices
have maximum support degree $O(x/r^{u-1})$. Erase every edge internal
to every remaining support. This removes all ordinary $B$-copies there,
using $O(sx/r^{u-1})$ edges and maximum deletion degree
$O(x/r^{u-1})$. Neither budget alone can permit this attack. Hence
$x=\Omega(r^{u-1}\max(a,k/s))$. Combining proves~\eqref{eq:support}.

Take $B$ of order $b$. Equation~\eqref{eq:support} and the bounded number of supports
per edge imply $e(G)=\Omega(nD)$. 

For the host bound let $B,J$ attain $P$ in~\eqref{eq:params} and discard
isolates from $J$. Suppose first $p_0=cP\le1$. At $p_0$ the expected
number of injections of $J$ into the host is at most
$c^{e(J)}nD_B$. For every overlap $I\subseteq J$ with an edge,
\[
                  n^{v(I)-1}p_0^{e(I)}\ge c^{e(I)}D_B .
\]
The contribution of this overlap to the variance divided by the
square of the expectation is $O(1/(n^{v(I)}p_0^{e(I)}))$.
Summing the finitely many shapes shows that whp there are at most
$2c^{e(J)}nD_B$ injections. If $p_0>1$, even the complete graph
has at most $n^{v(J)}<c^{e(J)}nD_B$ injections. Assign to each
$B$-support in the output an injection of $J$ on it. One edge of
that injection determines a pair contained in only boundedly many
supports. For $c$ small enough this contradicts \eqref{eq:support},
uniformly over all outputs. Downward coupling handles every $p\le cP$.
\end{proof}

\subsection{Qualitative consequence}

\begin{proof}[Proof of Theorem~\ref{co:criterion}]
Suppose all blocks of a forbidden graph $Q$ embed into targets.
Root the block tree in each component, fixing a target embedding of each
block and the role of its attaching vertex. Put $h=v(Q)$. Following
\cite[Claim~2.3]{DHKZ}, in a current set $U$ call $x$ bad for a role if
some set of at most $h$ vertices of $U\setminus\{x\}$ meets every induced copy of that target with
$x$ in the specified role. Draw arcs from each bad vertex to the bad
vertices in its chosen blocking set. The underlying graph is
$2h$-degenerate. An independent set of bad vertices cannot have size $s$:
a target in that set contradicts the blocking property at its specified
vertex. Thus there are fewer than $(2h+1)s$ bad vertices per role.

Remove all bad vertices for all roles simultaneously for $h+1$ rounds.
Only $O_Q(s)$ vertices are lost. Place distinct component roots in the
innermost set. Moving out one layer per block, choose a copy in the
required role avoiding the already embedded vertices of $Q$ except
its root. Keep only the image of the block, so auxiliary vertices of
the target may be reused and the number to avoid is at most $h$.
This embeds $Q$ as an ordinary subgraph, a contradiction.

Bounded maximum degree gives a linear independent set. If $np^{d_1}$ is
bounded along a subsequence, couple upwards to $p_0=Cn^{-1/d_1}$ there.
For a subgraph $J$ attaining $d_1$, the number of copies is $O(n)$ whp.
Its mean is $O(n)$ and each overlap $I$ with an edge has
$n^{v(I)}p_0^{e(I)}=\Omega(n)$, giving variance $O(n)$. Sampling
vertices at a small constant rate and removing one vertex per surviving
$J$ gives a linear ordinary $J$-free set.

Conversely, take $g$ fixed at least four and at least the order of each
forbidden graph. Assume compatibility and the two divergence conditions.
By splitting at cut vertices and considering components,
$d_1=\max_{B\in\B}m_1(B)$. Thus $np^{d_1}\to\infty$ implies
$\min_B\rho_B\to\infty$. With the stated budgets, $H=O(\log r)$. Take $r\to\infty$
slowly enough that $D=o(\min_B\rho_B)$, $D=o(w)$ and $D=n^{o(1)}$.
Then $p/P\to\infty$, so Theorem~\ref{th:main} applies. Here we can first choose an integer $u\to\infty$ sufficiently slowly
and then use $s=\lceil n/u\rceil$, so $r\sim u$.
\end{proof}

\section{Forbidding triangles and five-cycles}\label{sec:fs}

We return to the question in the first paragraph. Here the forbidden
family allows more configurations than $\loc_g(\F)$ for large $g$.
We will exploit this freedom by treating edges of the seven-cycle as
individual members. In this section we use the following notation.

Let $B=K_{3,3}$ and $F_*=B\sqcup C_7$. We ask for a spanning subgraph
$G$ of the binomial random graph $G_{n,p}$ containing neither $C_3$
nor $C_5$ as an ordinary subgraph. Require also that every $s$ vertices
induce a graph containing an induced $F_*$ even after deletion of any
set of at most $k$ edges and a further graph of maximum degree at most $a$. The same
$G$ must work for all sets and all deletions. Write
\[
 r=n/s,\quad L=\log r,\quad D=r^5L,\quad R=D/n^{1/4}.
\]
Throughout this section, $s,r\to\infty$ and $k=\lfloor\kappa sL\rfloor$,
$a=\lfloor\beta L\rfloor$ for fixed $\kappa,\beta\ge0$.
Let $\tau=\kappa+\beta/2$ and let $\lambda_\tau>\tau$ satisfy
\[
 \lambda_\tau-\tau+\tau\log(\tau/\lambda_\tau)=1,\qquad
 \lambda_0=1,\qquad p_*=(72\lambda_\tau L/s^5)^{1/9}.
\]
We use the continuous interpretation of $x\log x$ at zero.
The factor $72$ is $|\Aut(B)|$. Uniqueness follows since the left side
is strictly increasing from zero to infinity on $(\tau,\infty)$.

\begin{thm}\label{th:fs}
The following assertions hold with probability tending to one.
\begin{enumerate}[label=(\roman*)]
\item If $R=o(1)$, then $p_*$ is a sharp threshold for the stated
property. For fixed $0<\eps<1$, it holds at $p\ge(1+\eps)p_*$
and fails at $p\le(1-\eps)p_*$. In the positive case the output may
be required to have maximum degree $O(D+n(L/s^6)^{1/7})$.
\item Suppose $R\to\infty$. Put $N=\min(n,\lfloor s^{16/15}\rfloor)$
and $R_N=(N/s)^5\log(N/s)/N^{1/4}$. Then $R_N\to\infty$.
For \emph{each} fixed $K>0$, the property fails whenever
\[
                         p\le K p_*\,\frac{R_N^{4/45}}{(\log R_N)^{2/9}}.
\]
In fact, for $s\ge\sqrt n$ the same probability bound rules out even a
$C_5$-free spanning subgraph having an ordinary $B$ on every $s$ vertices,
without further deletions.
\end{enumerate}
\end{thm}

The scale is $s=n^{19/20}(\log n)^{1/5}$ up to constant factors,
since $R^4=r^{20}L^4/n$. For $r\sim n^\delta$
with $0<\delta<1$, the first assertion applies below $1/20$, and
the second applies at and above $1/20$. The range $R=\Theta(1)$
and the optimal probability above the transition remain open here.
For a simpler, slightly weaker consequence, the multiplier in (ii)
grows faster than $R_N^{1/12}$. Thus at $s\sim n^{19/20}$ no fixed
multiple of $p_*(\log n)^{1/12}$ suffices. At $s\sim n^{2/3}$ even
$p_*s^{1/180}$ times any fixed constant is insufficient.
Both statements concern the cost of finding a graph in a random host.

\subsection{Linear packings at the threshold}

Count a copy by its edge set, with its vertices as support. Linearity
requires the supports of any two distinct copies to meet in at most
one vertex. In particular we can use at most one copy on any support.
Fix a $t$-set, $t\asymp s$, and take all ordinary copies of
$H=B$ or $C_7$ in it, at edge probability $p_H$ with
$p_H^{e(H)}=\Theta(L/s^{v(H)-1})$. Assume $r\le n^{1/16}$.
The mean $\mu$ is $\Theta(tL)$. For an overlap on $i\ge2$ vertices
and $j$ common edges between different copies, the common subgraph
is proper. With $d_H=e(H)/(v(H)-1)$ we have
\[
 i-1-j/d_H\ge\alpha_H,\qquad
               \alpha_B=4/9,\quad \alpha_{C_7}=1/7.
\]
For $B$ the maximum common edge counts at $i=2,3,4,5,6$ are bounded
by $1,2,4,6,8$, respectively. For $C_7$ use $j\le i-1$.
Thus $\Delta_*=O(t^{1-\alpha_H}L^2)$, by multiplying $\mu^2$ by
$O(t^{-i}p_H^{-j})$ and summing. This bound also holds on the union
of two $t$-sets when identical copies are counted only once.

\begin{lem}\label{le:fs-pack}
Let $M$ be the maximum size of a linear subfamily of successful copies
in the $t$-set. For integers $0\le T<\mu$,
\[
 \PP(M\le T)\le\exp\{-\mu\ph(T/\mu)+o(tL)\},\qquad
                  \ph(x)=1-x+x\log x .
\]
\end{lem}
\begin{proof}
Use Lemma~\ref{le:loss}(i) with the pairs of the support as resources.
The weight through each pair is $O(\mu/t^2)$, so that
$b_0a_0T=O(L^2)=o(tL)$. The overlap estimate gives $\Delta_*=o(tL)$.
\end{proof}

\subsection{Construction below the transition}

\begin{proof}[Proof of the positive assertion of Theorem~\ref{th:fs}(i)]
Assume $R=o(1)$. We can take the union of two independent random graphs,
the first at $p_B=(1+\eps/2)p_*$ and the second at
$p_7=(A L/s^6)^{1/7}$ for a large fixed $A$. Since $p_7=o(p_*)$,
their union can be coupled inside the given host. Put $d_7=np_7$
and $D'=D+d_7$. We have
\[
 D'=o(n^{1/4}),\qquad Dd_7=o(sL),\qquad D'=o(s),
\]
as $r\le n^{1/20}$ and $d_7=n^{1/7}r^{6/7}(AL)^{1/7}$.

Take $t=\lfloor(1-\eta)s\rfloor$. For $B$ and $C_7$, respectively, the
means on a $t$-set divided by $sL$ tend to
\[
 (1+\eps/2)^9\lambda_\tau(1-\eta)^6
 \quad\text{and}\quad A(1-\eta)^7/14.
\]
Choose $\eta>0$ small and $A$ large. By continuity, for both limiting
values $w$ there is a common $\rho>0$ such that $w>\tau+4\rho$ and
$w\ph((\tau+4\rho)/w)>1$. Lemma~\ref{le:fs-pack} and
$\log\binom nt\le(1+o(1))sL$ give, simultaneously on every $t$-set,
linear packings of at least $(\tau+4\rho)sL$ copies of each type
in its own random graph, with high probability.

\paragraph{Removing intersecting copies of $B$.}
Include all vertex pairs of a support among its resources, even when
they are nonedges. Among successful $B$-copies select a maximal
collection of conflicting pairs, each consisting of two different
copies sharing a resource, such that the resource unions of different
selected pairs are disjoint. Remove every copy sharing a resource
with any selected pair. The survivors are linear.

For clarity, for a probability $p$ of order at least
$(L/s^5)^{1/9}$ the total conditional weight of copies meeting an
already exposed bounded configuration in $i\ge2$ vertices and reusing
$j$ edges is
\begin{equation}\label{eq:fs-ext}
 O(n^{6-i}p^{9-j})
        =O\left(\frac{n^5p^9}{n^{i-1}p^j}\right).
\end{equation}
If the reused graph is proper, $n^{i-1}p^j\ge np$ by the five
edge bounds above and $p\ge n^{-5/9}$. If the whole copy is reused,
the contribution is $O(1)$. At $p_B$ the proper bound is $o(1)$,
since $D/(np_B)=o(1)$.

We show that fewer than $\rho sL$ members of any one of our packings
in any $t$-set are lost at this step, with high probability. For a
fixed set call a packing member an anchor. A witness consists of an
anchor and a conflicting pair responsible for its removal. Count all
possible witnesses requiring only the success of their copies. The
total weight is $o(sL)$. Indeed, after the anchor, expose first a
different copy sharing a pair with it, at cost $o(1)$ by
\eqref{eq:fs-ext}. If the anchor is outside the conflict, expose the
other member next, at cost $O(1)$, allowing complete reuse.

By Lemma~\ref{le:loss}(ii) this costs $\exp(-\omega(sL))$ for
$\rho sL$ lost anchors, enough for the union bound over all $t$-sets.

\paragraph{Removing short cycles.}
Regard each successful edge of the second graph as a two-vertex
member of the system. Discard such edges internal to any surviving
$B$-support. Even counting all successful first-layer copies before
selection, independence bounds the expected loss by
$O(nD p_7)=O(Dd_7)=o(sL)$,
so with high probability fewer than $\rho sL$ members of any
$C_7$-packing are hit. The mixed system is now linear.

A Berge cycle of length $j$ consists of $j$ distinct members and
$j$ distinct vertices, with the $i$th vertex in the $i$th and next
members cyclically. Choose a maximal collection of Berge cycles of
lengths three through five with no member used twice. Delete all
members of the selected cycles. The remaining system has no such cycle.

Again fewer than $\rho sL$ anchors of each packing are lost with high
probability. To see this, the weight of possible members through
any prescribed pair is $O(D'/n)$. For a lost $B$-anchor, one of the
chosen cycles contains that very member. Fix its two connecting
vertices. The remaining path of length $l\le4$ between them has
total weight $O((D')^l/n)$, by summing over at most $n^{l-1}$
intermediate vertices. These products of weights are valid on linear
tuples. For a lost $C_7$-anchor a chosen cycle uses at least one of
its seven auxiliary edges. Fix the exact nonempty set of shared edges and
their positions and orientations. They cannot fill the cycle, since
a seven-cycle has no shorter cycle. The remaining members form one
or more paths of total length at most four with specified endpoints.
Their total extension weight is $O((D')^4/n)=o(1)$. Here the two
random graphs have separate edge variables, and all shared auxiliary
edges have already been specified.

The total weight of the resulting anchor-and-cycle witnesses on a
fixed set is therefore $o(sL)$. The anchors of a given type have
disjoint trial sets, as do the selected cycles. Lemma~\ref{le:loss}(ii), now with the trial sets themselves as
resources, gives the required simultaneous estimate.

\paragraph{Passing to a graph.}
Retain precisely the edges supplied by surviving members. A simple
odd cycle of length at most five cannot lie in a single member.
Compressing successive cyclic runs supplied by the same member would
give a closed walk of length at most ten without immediate reversals
in the bipartite incidence graph. This contains a cycle, contradicting
linearity or the absence of short Berge cycles. Thus $C_3,C_5$ are
absent. Each surviving $B$ is induced, as is every surviving seven-cycle,
because any chord would create a triangle or a five-cycle. The total
weight of members through a vertex is $O(D')$. Since surviving members
use disjoint trials, \eqref{eq:fs-fact} bounds the probability of more
than $C D'$ members there by $\exp(-\Omega(D'))$ for $C$ large.
This suffices over all vertices since $D'\ge d_7\gg\log n$.

In any $s$-set at most $\tau sL$ edges can be deleted by the adversary.
Each hits at most one member of either packing separately. On any
$t$ vertices inside the set an intact $B$ and an intact seven-cycle
therefore remain available. Choose the $B$ first, then avoid its vertices
and neighbours, at cost $O(D')=o(s)$. There are still $t$ vertices
from which to choose the seven-cycle. This proves the positive assertion.
\end{proof}

\subsection{A set on which the adversary succeeds}

\begin{proof}[Proof of the negative assertion of Theorem~\ref{th:fs}(i)]
We give the lower side of (i) for the slightly wider range
$r\le n^{1/16}$. By upward coupling we may work at
$p^9=72\lambda L/s^5$ for a constant
$\max\{\tau,(1-\eps)^9\lambda_\tau\}<\lambda<\lambda_\tau$.
We will hit all ordinary $B$-copies on some $s$ vertices in the host.
Restricting these deletions works in every spanning subgraph.

For a small constant $\delta>0$ set
\[
 t=\lfloor(1+\delta)s\rfloor,\quad h=\lfloor(t-s)/2\rfloor,\quad
 T=\lfloor(1-\delta)\tau sL\rfloor,\quad
 \mu=(t)_6p^9/72,\quad \nu=T/\mu .
\]
Here $(t)_j$ denotes the falling factorial. With $L_0=\log(n/t)$
we can ensure $\mu\ph(\nu)\le(1-\eta)tL_0$ for some fixed $\eta>0$
by continuity. Call a $t$-set good if it has at most $T$ copies of $B$
and one can designate an edge of each copy as either global or local, with at
most $k$ global designations and fewer than $h$ vertices receiving
more than $a$ local incidences, counting multiplicity.

We first lower bound the probability $q$ of goodness for a fixed set.
For its copy count $Y$, \eqref{eq:fs-pgf} and the local overlap
estimate give, uniformly over $0\le z\le1$,
\[
 \log Z(z)=\log\EE z^Y=(z-1)\mu+O(E),
 \qquad E=t^{5/9}L^2.
\]
The error from expanding the product is $O(\mu p^9)=O(E)$.
Set $\xi=t^{-1/10}$. For $\tau=0$ the single-set bound below
follows directly at $z=0$. For the remainder of its proof take
$\tau>0$, so $\nu$ stays away from zero and one, and set $z=\nu-\xi$. Under the tilted law
$\dd\PP_z=z^Y\dd\PP/Z(z)$, at $v=\pm\xi/4$ we have
\[
 \log\EE_z\exp(v(Y-z\mu))
      =z\mu(\ee^v-1-v)+O(E)\le\mu v^2+O(E).
\]
Since $\mu\xi^2\gg E$, the count lies in $[(\nu-2\xi)\mu,T]$ with
tilted probability tending to one.

Independently for each potential copy choose a uniform edge and give it
global status with probability $\kappa/\tau$, local otherwise.
Ignore absent copies. Conditional on $Y=y\le T$, the global count is
binomial with mean at most $(1-\delta)\kappa sL$, hence within budget
with probability tending to one. If $\beta>0$, fix an $h$-set $W$
and let $X_i$ count the endpoints in $W$ of the local designation
of potential copy $i$, or zero if global. Put $S_W=\sum I_i X_i$.
For small fixed $v>0$ we have $z\ee^{2v}\le1$. Using
\eqref{eq:fs-pgf} with $z_i=z\EE\exp(vX_i)$, dividing by $Z(z)$
and using symmetry gives
\[
 \log\EE_z\exp(v S_W)
 \le zv\mu\frac{\beta}{2\tau}\frac{2h}{t}+O(v^2\mu+E)
 \le (1-\delta)v\beta hL+O(v^2\mu+E).
\]
If all points of $W$ are overloaded, $S_W>\beta hL$.
For sufficiently small $v$ this costs $\exp(-\Omega(tL))$,
enough to sum over $2^t$ choices. When $\beta=0$ there are no
local designations. Returning from the tilted interval gives
\begin{equation}\label{eq:fs-single}
 q\ge\exp\{-\mu\ph(\nu)-O(\xi\mu+E+1)\}
   =\exp\{-\mu\ph(\nu)-o(t^2/n)\}.
\end{equation}
Indeed $rL=o(t^{1/10})$. The same estimate follows from $Z(0)$
in the zero-budget case.

For two sets sharing $j$ vertices write $\omega=(j)_6/(t)_6$
and let $q_j$ be their joint probability of goodness. Ignore the
designation condition in the upper bound. With $z=\ee^{-v}$, applying~\eqref{eq:fs-pgf} with factor $z^2$
on shared copies and $z$ on the others bounds the joint log
Laplace transform by $\mu[2(1-\omega)(z-1)+\omega(z^2-1)]+O(E)$.
Use Lemma~\ref{le:overlap} with $\psi(v)=\ee^{-v}-1$ and parameter
$-\log\nu$ (take a limit when $\nu=0$). Its rate is $\mu\ph(\nu)$.
By~\eqref{eq:fs-single} and~\eqref{eq:recovery},
\[
 \log(q_j/q^2)\le \frac{2\omega}{1+\omega}\mu\ph(\nu)+o(t^2/n).
\]
The coefficient is at most both $2(j/t)^6$ and $\sqrt{\omega}\le j/t$.
For a uniform pair of $t$-sets let $J$ be their intersection size.
At $j\le t/L_0^2$ the main exponent is at most $2j/L_0$.
The hypergeometric bound
$\EE\exp(vJ)\le\exp((\ee^v-1)t^2/n)$ for $v\ge0$ follows by
expanding the product over membership indicators.
At $j>t/L_0^2$, multiply $\exp((1-\eta)j L_0)$ by
$\PP(J=j)\le(\ee t^2/(nj))^j$. Their sum tends to zero.
Thus the second moment ratio for the number of good sets is
$\EE(q_J/q^2)\le\exp(o(t^2/n))$.

Let $V$ be the largest order of a set on which the copies can all
be hit within the fixed budgets. Omitting overloaded vertices from
a good set gives $V\ge t-h$. This has probability at least
$\exp(-o(t^2/n))$ by the second moment inequality. Expose independent
rows of edges from each vertex to its predecessors. Changing one row
changes $V$ by at most one, by omitting that vertex. Bounded
differences imply $\EE V\ge t-h-o(t)$ and then $V\ge s$ with
probability tending to one. Here $t^2/n\to\infty$.
This proves the negative assertion in (i).
\end{proof}

\subsection{A container obstruction above the transition}

\begin{proof}[Proof of Theorem~\ref{th:fs}(ii)]
First assume $r\le n^{1/16}$ and $R\to\infty$. Work by monotonicity
at $p^9=Y L/s^5$, where $Y=cR^{4/5}/(\log R)^2$ for an arbitrary fixed $c>0$.
In particular $Y\to\infty$, $Y\le n^{1/20+o(1)}$ and
$Y\le C r^{4/5}L^{4/5}$ since $r^4\le n^{1/4}$.

\paragraph{How many copies the output must supply.}
The proper-overlap bound in~\eqref{eq:fs-ext} is now at most
\[
 O(DY/(np))=O(n^{-1/6}L Y).
\]
Indeed $D/(np)\le n^{-4/9}r^{40/9}L$ for large $n$.
With high probability every pair of vertices belongs to only
boundedly many ordinary copies of $B$ in the host. To see this,
start at a pair and successively add copies containing it and
introducing a new vertex. Each step has a proper overlap. Summing
the products of the extension bounds over $n^2$ starting pairs
rules out sequences of any sufficiently large fixed length.
A maximal sequence covers all vertices of copies through its pair.
Also the expected number of pairs of different copies meeting in
at least two vertices is
\[
        O(nD Y^2 L n^{-1/6})=o(nD Y^{-6/5}).
\]
Here $n^{-1/6}Y^{16/5}L\le n^{-1/6+4/25+o(1)}=o(1)$.
By Markov's inequality we can ignore all copies involved in such
overlaps at a total loss $o(nD Y^{-6/5})$ with high probability.
Call the remaining copies isolated. They form a linear family.

Suppose an output contains a $B$ on every $s$ vertices.
For any $U$ of size $u=yn$, where $y\ge c_1Y^{-1/5}$ and $c_1>0$
is fixed, the output on $U$ must contain at least
\begin{equation}\label{eq:fs-many}
                   c_2 y^6 nD
\end{equation}
isolated copies. Here $c_2>0$ can be chosen independently of $c_1$,
with the threshold on $n$ allowed to depend on it.
Indeed $\log(yr)\ge L/3$ eventually. Consider the six-uniform
hypergraph of distinct supports of all $B$-copies of the output on
$U$. It has bounded pair degrees and independence number less than $s$.
If it has $ux$ edges then $x\to\infty$, by sampling at a small
constant rate and removing one vertex per surviving edge.
The sampling argument in the proof of~\eqref{eq:support} for
uniformity six uses only bounded pair degree, and gives
$s\ge c_3u(\log x/x)^{1/5}$. Consequently $x=\Omega((yr)^5 L)$. Subtracting the above global loss
proves~\eqref{eq:fs-many} simultaneously on all such sets.

\paragraph{Disjoint sparse sets in a container.}
Let $\eta=c_4Y^{-1/5}$ for a sufficiently small fixed $c_4>0$.
We first show that if a graph on $m\ge n/2$ vertices has at most
$c_5\eta^5 m^5$ five-cycles, for a small absolute $c_5>0$, then
some set $S$ of at least $\eta m/2$ vertices spans at most
$\eta|S|^2$ edges.

Otherwise the degrees $d_x$ sum to more than $2\eta m^2$.
Write $w_x(v)=|N(x)\cap N(v)|$ and $a_x=\sum_v w_x(v)$.
Then $\sum_x a_x=\sum_v d_v^2\ge 2\eta m\sum_x d_x$.
Retain the centres $x$ with $d_x>0$ and $a_x\ge\eta m d_x$.
Their $a_x$ sum to at least $\frac12\sum_v d_v^2\ge2\eta^2m^3$.
For each retained $x$ sample a subset $S_x$ by including each
vertex $v$ independently with probability $w_x(v)/d_x$.
Its expected size is $a_x/d_x\ge\eta m$. By the contrary assumption,
\[
 \EE e(S_x)\ge\eta\big(\EE |S_x|^2-(\eta m/2)^2\big)
             \ge \tfrac34\eta(a_x/d_x)^2.
\]
The number of closed walks of length five starting at $x$ is exactly
$2d_x^2\EE e(S_x)$: use two length-two walks from $x$ with an edge
between their endpoints. Summing over the retained centres and
using Cauchy--Schwarz gives at least
$(3\eta/2)(2\eta^2m^3)^2/m=6\eta^5m^5$ closed walks.
Only $O(m^4)=o(\eta^5m^5)$ have a repeated vertex among the five
positions. Each five-cycle contributes ten injective walks, a
contradiction for small $c_5$.

Now take a graph $C$ on $n$ vertices with at most
$c_5\eta^5 n^5/32$ five-cycles. While at least half the vertices
remain, take such an $S$ in their induced graph. Discard from $S$
those with degree in $S$ greater than $4\eta|S|$. Record the
remaining subset $U_i$ and remove only $U_i$ from further
consideration. Fix deterministic tie breaking. This gives disjoint
sets with $y_i=|U_i|/n\ge\eta/8$ and
$\Delta(C[U_i])\le8\eta|U_i|$, satisfying
\[
      H_0=\sum_i y_i^6\ge (\eta/8)^5\sum_i y_i\ge(\eta/8)^5/2.
\]
By~\eqref{eq:fs-many} an output needs at least $c_2 H_0 nD$ isolated
copies in these sets together. A spanning tree of $B$ bounds the
weight of all candidate copies in the graphs $C[U_i]$ by
\begin{equation}\label{eq:fs-light}
         \sum_i |U_i|(8\eta |U_i|)^5p^9=(8c_4)^5 H_0 nD.
\end{equation}
Choose $c_4$ small relative to $c_2$. We apply~\eqref{eq:fs-many}
with $c_1=c_4/8$, which is legitimate since $c_2$ was uniform in $c_1$.

\paragraph{Counting fingerprints together with their source copies.}
Use the five-uniform hypergraph on the pairs of $[n]$ whose
hyperedges are copies of $C_5$. Its average degree is $\Theta(n^3)$
and its maximum $j$-degrees for $j=2,3,4,5$ are respectively
$O(n^2),O(n),O(1),O(1)$. Apply the container theorem of Saxton and
Thomason~\cite[Corollary~3.6]{ST} with
\[
            \epsilon_0=c_5\eta^5/32,\qquad
            z=C_0 n^{-3/4}Y^{1/4}.
\]
In their notation the co-degree function at $z$ is at most
\[
 O\big((nz)^{-1}+(nz)^{-2}+(nz)^{-3}+n^{-3}z^{-4}\big)
                    \le \epsilon_0/(12\cdot5!)
\]
for sufficiently large $C_0$. Indeed the first term relative to
$\epsilon_0$ is $O(n^{-1/4}Y^{3/4})=o(1)$, while the last term is
$C_0^{-4}Y^{-1}$.
Both parameters lie in $(0,1/2)$ eventually. Thus every $C_5$-free
graph $I$ is contained in a graph $C$ with at most
$\epsilon_0 n^5$ five-cycles, determined by a tuple of
$O(\log Y)$ subsets of $E(I)$, each of size $O(zn^2)$.
Their total size is at most an integer
\[
                       f=O(n^{5/4}Y^{1/4}\log Y)
\]
which we take of that order.

Apply this to the union $I$ of the isolated copies in the supposed
output. Each tuple edge is supplied by one of these copies. There are
$j\le f$ distinct supplying copies, pairwise edge-disjoint.
For each copy its nine edges can be tagged by their membership in
the tuple in at most $\exp(O(\log Y))$ ways. Hence the total weight
of all descriptions, requiring only the supplying copies to be
present and dropping isolation, is bounded as follows. Take
$A_0=nD Y^{1+C_6}$ with a sufficiently large constant $C_6$ to
allow for the tags. As $A_0/f=\Theta(RY^{3/4+C_6}/\log Y)\to\infty$,
\[
 \sum_{j=0}^f\frac{A_0^j}{j!}
 \le(f+1)(\ee A_0/f)^f
 \le\exp(O(f\log R))=\exp(o(nD/Y)).
\]
Here $\log Y=O(\log R)$ and $Y^{5/4}\log^2 R=O(R/\sqrt{\log R})$.
In particular $f=o(nD/Y)$. Keeping the factorial avoids a loss of
order $\log n$ when $R$ grows slowly.

For each fixed valid description, its container and sparse sets $U_i$
are determined. Conditional only on the required source edges, the
copies avoiding these edges still have their original probabilities.
By~\eqref{eq:fs-many} at least $(c_2/2)H_0 nD$ additional edge-disjoint
copies in the graphs $C[U_i]$ together, avoiding the source edges, would be necessary.
Equations~\eqref{eq:fs-fact} and~\eqref{eq:fs-light} bound this
probability by $\exp(-\Omega(nD/Y))$. Summing over descriptions
proves impossibility with high probability. No independence after
conditioning on the actual choice of a container is used.

\paragraph{Larger values of $r$.}
If $s<\sqrt n$, a triangle-free graph must already have an independent
$s$-set, by taking a neighbourhood when the maximum degree is at least
$s$ and using greedy colouring otherwise. In the remaining case
restrict to the first $N$ vertices in Theorem~\ref{th:fs}.
If $N<n$, then $\log(N/s)\sim(\log s)/15$, $L\le\log s$ and
$R_N\asymp s^{1/15}\log s$. In particular $R_N\to\infty$ and
$N/s\le N^{1/16}$. The preceding proof, with the fixed constant
$c$ increased if necessary, rules out the required $C_5$-free output
on these $N$ vertices. The property on $s$-sets would be inherited
by restriction, proving (ii).
\end{proof}

\section{The cost of local and global defects}\label{sec:defects}

We now specialize to the target edge. We return to $d=np$ and
$L=\log d$ and assume throughout the rest of the paper that
\[
        p=o(1),\qquad d\to\infty,\qquad t/L\to\sigma\in(0,\infty).
\]
The local bound $t$ is integral. For the global rule $t$ may be real.
For a fixed deterministic integer sequence $g=g(n)\ge2$ as in
Theorem~\ref{th:gap} write $\mg=\clean_g(G_{n,p})\cup\{G_{n,p}\}$.
The parameters of a graph in $\mg$ will be written without the graph
argument when no confusion arises.

Kang and McDiarmid~\cite[Lemmas~12 and 13]{KM} identified the
constant $c_\sigma$ from Theorem~\ref{th:gap} and proved the
corresponding lower bound for $\chi_\Lo(G_{n,p})$. In their final
section they discuss a matching argument for $p=n^{-o(1)}$.
Kang's Conjecture~4.16~\cite{Kang} predicts the matching leading
term. Kang and McDiarmid~\cite[Theorem~11 and pp.~16--17]{KMres}
give sharp constants at fixed density and discuss the missing upper
bound for sparse binomial graphs. Our result gives
$\chi_\Lo\sim d/(c_\sigma\log d)$ throughout the above sparse regime,
including $d$ growing arbitrarily slowly. The more precise statement
below distinguishes the two budgets even on graphs of growing girth.

For comparison, Fountoulakis, Kang and McDiarmid~\cite[Theorems~1 and 3]{Stable}
obtain fine results for fixed $p,t$ under a maximum degree constraint.
Their average degree result~\cite[Theorem~1]{FKM} assumes, in particular,
$p>n^{-1/3+\epsilon}$ and $t=o(\log n/\log\log n)$. The discussion
after that theorem anticipates a logarithmic difference between the
two set sizes. Here $t$ grows proportionally to $\log(np)$ and the
partition problem allows the total budget to be distributed across
classes.

\subsection{Locations and counts}

For real $x>1+t/p$ set
\begin{align*}
 y_x&=t/(x-1),\qquad
 \theta_x=\log\frac{p(1-y_x)}{y_x(1-p)},\\
 \KL(y\Vert p)&=y\log(y/p)+(1-y)\log((1-y)/(1-p)),\\
 I(x)&=\frac{x-1}{2}\KL(y_x\Vert p),\\
 A_\Lo(x)&=\tfrac12\log(2\pi t)+\log(1-\exp(-\theta_x/2)),
       \qquad A_\Gl(x)=0,\\
 \cost_j(x)&=I(x)+A_j(x),\qquad j\in\{\Lo,\Gl\}.
\end{align*}
For $z=0,1$ define $x_j(z)$ by
\begin{equation}\label{eq:roots}
                \cost_j(x_j(z))=\log(n/x_j(z))+z.
\end{equation}
These roots exist uniquely for large $n$ and satisfy
$px_j(z)\sim c_\sigma L$. Indeed $I(cL/p)/L$ tends to
$(c-\sigma+\sigma\log(\sigma/c))/2$ for $c>\sigma$,
$A_j$ is nondecreasing, and
\begin{equation}\label{eq:slope}
 I'(x)=\tfrac12\log((1-y_x)/(1-p))
       \sim \tfrac p2(1-\sigma/c_\sigma)
       \qquad\text{when } px\sim c_\sigma L.
\end{equation}
In this neighbourhood $A_j'(x)=O(1/x)$.

\begin{thm}[Class sizes and counts]\label{th:precise}
With high probability, uniformly over graphs in $\mg$, for
$j=\Lo,\Gl$ we have
\[
          n/\chi_j=x_j(0)+o(1/p),\qquad
          \alpha_j=x_j(1)+o(1/p).
\]
More precisely, let $q=q(n)$ be a deterministic integer, $m=n/q$, $pm\sim c_\sigma L$,
and let $Z_j(q)$ count all admissible maps $[n]\to[q]$, allowing unused colours.
Both assertions below are uniform over $\mg$.
If $\log q-\cost_j(m)$ is bounded below by a positive constant, then whp
\begin{equation}\label{eq:entropy}
          n^{-1}\log Z_j(q)=\log q-\cost_j(m)+o(1).
\end{equation}
If this difference is bounded above by a negative constant, then
$Z_j(q)=0$ whp.
\end{thm}

The shift from $0$ to $1$ in~\eqref{eq:roots} is the term $+1$ in
$m^{-1}\log\binom nm=\log(n/m)+1+o(1)$. For a partition the
corresponding entropy per vertex is just $\log q$. Subtracting the
root equations and using~\eqref{eq:slope} gives~\eqref{eq:separation}.
At a common $t$, $A_\Lo=\tfrac12\log L+O(1)$ near the roots,
giving~\eqref{eq:rules} and hence Theorem~\ref{th:gap}.

\paragraph{Mixing the two allowances.}
Let $\chi(G;k,a)$ be the minimum chromatic number after removing at most
$k$ edges and a further graph of maximum degree at most $a$.
Both budgets are nonnegative integers. Put $b=2k/n$ and $t=a+b$.
Equivalently the monochromatic edges must admit a split of this kind.
For a set of $m$ vertices use the proportional allowance
$\lfloor mb/2\rfloor$ in place of $k$ and the same degree bound $a$.
Write $\alpha_{\mix}$ for the largest order of a set whose induced
edges admit this split.
\begin{thm}[Transition between budgets]\label{th:mix}
Suppose $t/L\to\sigma\in(0,\infty)$ as before. Write
$J=\max(0,\log(\sqrt t/(1+b)))$. Then whp, uniformly for $G\in\mg$ and for both
$x=n/\chi(G;k,a)$ and $x=\alpha_{\mix}(G)$,
\begin{equation}\label{eq:mixed}
            I(x)=L-\log L-J+O(1).
\end{equation}
The constants can be taken uniform when $t/L$ stays in a compact
subinterval of $(0,\infty)$.
\end{thm}

For example, if $pL=O(1)$ and $t=\sigma L+O(1)$, expansion of
$I(x)=(px-t+t\log(t/(px)))/2+O(1)$ near the roots gives
\begin{align*}
 pn/\chi_\Lo&=c_\sigma L-\frac{3\log L}{1-\sigma/c_\sigma}+O(1),\\
 pn/\chi_\Gl&=c_\sigma L-\frac{2\log L}{1-\sigma/c_\sigma}+O(1).
\end{align*}
Under these same additional assumptions, for $b=L^{\rho+o(1)}$ with $0\le\rho\le1$, the numerator coefficient
for the mixed colouring is $2+(1-2\rho)_+$ up to $o(1)$.
In particular the transition occurs at $b$ of order $\sqrt t$.
For larger $pL$ the exact binomial rate in~\eqref{eq:roots}
and~\eqref{eq:mixed} retains corrections that could exceed the displayed
logarithmic terms.

\begin{cor}[The deletion budget for a prescribed palette]\label{co:palette}
Fix $c>2$ and let $q=\lfloor d/(cL)\rfloor$. Let $\sigma\in(0,c)$
solve $c-\sigma+\sigma\log(\sigma/c)=2$. Uniformly for graphs in
$\mg$, the minimum maximum degree of a graph whose removal permits
a proper $q$-colouring is $(\sigma+o(1))L$ whp. The minimum number
of edges whose removal does so is $(\sigma+o(1))nL/2$ whp.
If $pL=O(1)$, the two minima, the second multiplied by $2/n$, are
respectively
\[
      \sigma L+\frac{3\log L}{\log(c/\sigma)}+O(1),
      \qquad
      \sigma L+\frac{2\log L}{\log(c/\sigma)}+O(1).
\]
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:precise} with $t/L$ just above and below
$\sigma$, using monotonicity in the budget. For the refinements set
$m=n/q$, so $pm=cL+o(1)$. For $t=\sigma L+u$ with $u=O(\log L)$,
\[
 I(m)=L-\tfrac12 u\log(c/\sigma)+O(1),\qquad
 \log q=L-\log L+O(1).
\]
The expansion error is $O(1+pL+u^2/L)$. Adding $A_j(m)$ and taking
$u$ a sufficiently large constant above or below the proposed
correction gives the two signs of the gap in Theorem~\ref{th:precise}.
Rounding the local threshold changes it by at most one.
\end{proof}

\subsection{A single class}

We work with integer $m$ such that $pm\sim c_\sigma L$.
Write $y=y_m$, $\theta=\theta_m$ and $I=I(m)$. Then
$y/p\to\sigma/c_\sigma$ and $\theta\to\log(c_\sigma/\sigma)>0$.
Under the law with edge probability $y$, if $D_v$ are the degrees,
the likelihood ratio of the original law to this law is
\begin{equation}\label{eq:likelihood}
      \exp\left(-m I-\frac{\theta}{2}\sum_v(t-D_v)\right).
\end{equation}

We use three decreasing events on a class. In the local case require
$\Delta\le t$. In the global case require at most $mt/2$ edges.
In the mixed case require a split with local bound $a$ and at most
$\lfloor mb/2\rfloor$ additional edges. For the global and mixed
cases also impose the auxiliary cap $\Delta\le t+t^{2/3}$.
Write $P$ for the probability of the indicated event.
We will use the cap only for constructions.

\begin{lem}\label{le:cost}
In the two pure cases $-\log P=m\cost_j(m)+o(m)$.
For the mixed event $-\log P=m(I+J+O(1))$.
\end{lem}

\begin{proof}[Proof of Lemma~\ref{le:cost}]
We first record the point probability estimates used in all three cases.

First, in a graph on $s$ vertices with
independent edge probability $y$, write $v=y(1-y)$. If $v=o(1)$ and
$sv\to\infty$, every specified degree sequence has probability at most
\begin{equation}\label{eq:fourier}
                     (2\pi sv)^{-s/2}\exp(o(s)).
\end{equation}
With an absolute constant $C$, the cruder bound $(C/\sqrt{sv})^s$
holds for all $s\ge1$ and $0<y<1$.

For the first estimate apply Fourier inversion on the torus with
normalized Lebesgue measure. By
$|1-y+y\exp(iu)|\le\exp(-v(1-\cos u))$, the absolute integrand is at most
\[
 \exp\left[-v\sum_{i<j}(1-\cos(x_i+x_j))\right].
\]
With $S=\sum_i\cos x_i$, the sum in the exponent is at least
$(s^2-S^2)/2-s$, by expanding the square and removing the diagonal.
If $|S|\le s(1-(sv)^{-1/2})$ the integral on this region is at most
$\exp(-\Omega(s\sqrt{sv}))$. Otherwise, for one of the two signs, the
sum is at least $(1-o(1))s\sum_i(1\mp\cos x_i)-s$.
The integral factors after dropping the region restriction. The
one-dimensional estimate
\[
 (2\pi)^{-1}\int_{-\pi}^{\pi}\exp(-z(1-\cos x))\,\dd x
                  \sim (2\pi z)^{-1/2}
\]
follows by scaling and dominated convergence, using
$1-\cos x\ge 2x^2/\pi^2$. Since $vs=o(s)$ this proves
\eqref{eq:fourier}. For the cruder estimate reveal all edges from
vertex $i$ to its successors at step $i$. The new number is binomial
with maximum atom at most $C/\sqrt{(s-i)v}$ for $i<s$, by Stirling's
formula. Multiply over $i<s$ and increase the absolute constant.

Second, in $G(m,y)$ suppose $d_1,\ldots,d_m$ are nonnegative integers
with even sum, $\bar d=m^{-1}\sum d_i=t+O(1)$ and
$|d_i-t|\le C\sqrt t$. Then their joint probability is at least
\begin{equation}\label{eq:enum}
                   (2\pi t)^{-m/2}\exp(-O(m)).
\end{equation}
If $|d_i-t|\le C$ the loss is only $\exp(-o(m))$.
The constants in these assertions may depend on $C$.

Here are the details for the two possible ranges of $t$.
If $t\ge m^{1/4}$, set $M=\sum d_i/2$ and $y'=\bar d/(m-1)$.
Apply Liebenau and Wormald~\cite[Theorem~1.4]{LW} to $G(m,M)$.
Their mean degree dominates every fixed power of $\log m$,
$y'=o(1)$, and the deviations are at most $\bar d^{0.55}$ for large $m$.
Their correction factor is bounded below by a positive constant since
$\sum_i(d_i-\bar d)^2=O(m\bar d)$. Thus the degree probability is at
least a constant times that of independent $\operatorname{Bin}(m-1,y')$
variables conditioned on sum $2M$. Dropping the conditioning denominator
only decreases this estimate. By Stirling's formula the product is at
least $(2\pi t)^{-m/2}\exp(-O(m))$, with error $o(m)$ in the exponent
for bounded deviations. In $G(m,y)$ the probability of exactly $M$ edges
is $\exp(-O(m/t+\log m))=\exp(-o(m))$ by the same formula.

For $t<m^{1/4}$ pair $2M$ labelled half-edges having the prescribed
degrees. The probability of simplicity is at least $\exp(-o(m))$.
Indeed the expected number of loops plus pairs of parallel edges is
$O(t^2)$, by summing probabilities of specified one- and two-pair
events. At least half the pairings have $O(t^2)$ such defects.
Repair a loop or one extra parallel edge $uv$ by switching it with
an ordinary simple edge $xy$ outside the endpoints and their
neighbourhoods, creating $ux,vy$. This also works when $u=v$.
At most $O(t^2)$ edges are excluded at each step and $M\gg t^2$.
Fix a deterministic repair order. A final pairing has at most
$(2M)^{O(t^2)}=\exp(o(m))$ preimages, by recording the switched
half-edges in reverse. This proves the simplicity estimate.
Consequently the log probability in $G(m,y)$ equals
\[
 \log\frac{(2M)!}{2^M M!\prod_i d_i!}
      + M\log y+\left(\binom m2-M\right)\log(1-y)+o(m).
\]
Stirling's formula gives
$-\tfrac m2\log(2\pi t)-\sum_i d_i\log(d_i/\bar d)+o(m)$,
since $\bar d(1+\log(t/\bar d))-t=O(1/t)$ and the remaining
errors are $O(t^2+m/\sqrt t+\log m)=o(m)$.
The sum is $O(\sum_i(d_i-\bar d)^2/t)$, proving~\eqref{eq:enum}.

\paragraph{Local and global rules.}

For the local upper estimate apply~\eqref{eq:fourier} under the tilted
law in~\eqref{eq:likelihood}. Sum the nonnegative integer deficits
$t-D_v$ independently with weights $\exp(-\theta(t-D_v)/2)$.
The resulting geometric factor is $(1-\exp(-\theta/2))^{-m}$.
Since $my(1-y)\sim t$, this gives the asserted upper estimate on $P$.
For the lower estimate restrict all deficits to $0,\ldots,K$ with
$K$ fixed and positive, and require even degree sum. The parity
condition retains a fraction $1/2+o(1)$ of the weighted sum, as is
seen by evaluating the generating polynomial at $1$ and $-1$.
Use the bounded-deviation case of~\eqref{eq:enum} and then let
$K\to\infty$. This proves the local estimate.

The global upper estimate follows directly from~\eqref{eq:likelihood}.
For the lower estimate set $\eta=t^{-1/4}+(t/m)^{1/4}=o(1)$ and use
probability $(t-\eta)/(m-1)$. By the binomial tail bound and Harris's
inequality the degree cap holds with probability at least
$\exp(-O(m\exp(-\Omega(t^{1/3}))))$. The probability that the average
degree is outside $[t-2\eta,t]$ is at most
$2\exp(-\Omega(m\eta^2/t))$. This is negligible compared with the
previous lower bound, since $m\eta^2/t\to\infty$ and
$\eta^2/t\ge t^{-3/2}$. On the intersection with $y'=(t-\eta)/(m-1)$ we have
$\dd\PP_p/\dd\PP_{y'}=\exp(-mI+O(m\eta))=\exp(-mI+o(m))$. This gives the required lower bound.

\paragraph{Mixed budgets and a degree-constrained subgraph.}

If a split is feasible, the monochromatic degrees within a class satisfy
\begin{equation}\label{eq:deficit}
 \sum_v D_v\le mt,\qquad
 \sum_v(D_v-a)_+\le mb,\qquad
 \sum_v |D_v-t|\le 2mb+\sum_v(t-D_v).
\end{equation}
Take a sufficiently small fixed $c>0$ with $2c<\theta$.
The deficit term of~\eqref{eq:likelihood} combines with these bounds
to give
\[
 \exp\left(-\frac\theta2\sum_v(t-D_v)\right)
       \le e^{2cm}\prod_v\exp(-c|D_v-t|/(1+b)).
\]
Each one-dimensional sum is $O(1+b)$. The crude point bound
and the edge count bound together give $\log P\le-m(I+J)+O(m)$.

If $b\le 40$, for a lower bound just use the pure local rule with
integer bound $a$. This changes $I$ by $O(1)$ since its partial
derivative in $t$ is $-\theta/2$.
For $b>40$, take $M=\lfloor m(t-20)/2\rfloor$, put
$\bar d=2M/m$, and let $w=\min(b,\sqrt t)/100$.
Consider degree sequences with sum $2M$ and each entry within $1+w$
of $\bar d$. There are at least $(c_0\min(1+b,\sqrt t))^m$ such
sequences, for an absolute $c_0>0$. Start with the balanced integer
sequence, and add integer increments in $[-w,w]$ summing to zero.
For even $m$ the number of choices is at least
$(2\lfloor w\rfloor+1)^m/(2mw+1)$ by Cauchy--Schwarz on the two
half sums. For odd $m$ leave one increment zero. Thus~\eqref{eq:enum}
gives probability at least $\exp(-mJ-O(m))$ under $G(m,y)$.

We show that, except on a tilted event of much smaller probability,
such a graph contains a subgraph of maximum degree at most $a$ with
at least $ma/2-4m$ edges. It then meets both budgets, since
$M\le m(t-20)/2$ and all degrees are at most $t+t^{2/3}$.
Construct a bipartite graph with left and right copies of the vertices
and arcs in both directions for every edge. Give these arcs capacity
one and each source-to-left and right-to-sink arc capacity $a$.
By max-flow min-cut, the deficiency from $ma$ is the largest value of
\[
         a(|S|-|T|)-e^\to(S,\overline T)
\]
over subsets $S,T$ of the original vertex set, where $e^\to$ counts
directed incidences. For positive deficiency assume $|T|<|S|$ and, by replacing
$(S,T)$ with $(\overline T,\overline S)$, also $|S|+|T|\le m$.
Put $s_0=\bar d-a$, $w'=1+w$. By the degree bounds the deficiency
is at most
\[
            (s_0+w')|T|-(s_0-w')|S|.
\]
For $|S|\le m/\sqrt t$ this is at most $2w'm/\sqrt t\le m$
for large $m$. Otherwise positivity forces $|T|\ge |S|/2$,
as $s_0\ge b-21$ and $3w'<s_0$. Hence $|S|\le2m/3$ and
\[
 e^\to(S,T)> a|T|+(s_0-w')|S|\ge(\bar d-w')|T|.
\]
In $G(m,y)$ the expectation is at most $(2/3+o(1))t|T|$.
The sum has independent summands of weights at most two, so the
probability of this inequality is $\exp(-\Omega(m\sqrt t))$ by
Chernoff's bound. Even after summing over $4^m$ pairs this is
negligible compared with $\exp(-mJ-O(m))$.

An integral flow of size at least $ma-m$ now suffices. Retain every
edge used in both directions. The singly used edges have degree at
most twice the remaining capacity at each vertex. In each connected
component add an auxiliary vertex joined to all odd-degree vertices
if necessary. Follow an Euler tour, taking alternate edges. If the tour
has odd length start at the auxiliary vertex if present, and choose
the smaller alternating set. Remove auxiliary edges. This respects
the capacities. In a component with $o_C$ odd-degree vertices it loses
at most $(o_C+1)/2$ edges relative to half the number of singly used
edges. The total loss is at most $m$. This proves the claimed weaker
bound $ma/2-4m$. Finally~\eqref{eq:likelihood} costs $\exp(-mI-O(m))$
on these degree sequences.
\end{proof}

\section{From one class to a partition}\label{sec:partitions}

Write $B(m)=\cost_j(m)$ for a pure rule and $B(m)=I(m)+J$ for
the mixed rule. In estimates containing an additive $o(1)$ per vertex
for pure rules, allow instead a bounded error for the mixed rule.
We continue to assume $pm\sim c_\sigma L$. In lower bounds on
counts and feasible sizes it suffices to work in the original host.
Every feasible map or set remains feasible in every subgraph obtained
by edge deletion. For upper bounds we must allow all outputs at once.

\subsection{The first moment for unequal classes}

For integer $q$ put $m=n/q$, possibly nonintegral. For any fixed map
to $q$ colours let $m_i$ be its nonempty class sizes and
$H=\sum_i\binom{m_i}2\ge n(m-1)/2$.
Let $H_0=n(m-1)/2$. In the original host, change the probability on
all $H$ possible monochromatic pairs to $y=y_m$. If the monochromatic
degrees are $D_v$, the likelihood ratio is exactly
\[
 \exp\left[-nI(m)-\tfrac{\theta_m}2\sum_v(t-D_v)
                  -(H-H_0)\log\frac{1-y}{1-p}\right].
\]
For the probability that this map works in \emph{some} member of
$\mg$, apply Corollary~\ref{co:clean} with these same $H$ pairs.
We may include the original host by allowing the empty packing in
Lemma~\ref{le:local}. For $g=2$ use $\xi_n=0$. As
$\log((1-y)/(1-p))\sim p(1-\sigma/c_\sigma)$,
the negative term absorbs the excess cost on all $H-H_0$ pairs, giving
\[
 \xi_np H-(H-H_0)\log\frac{1-y}{1-p}\le \xi_np H_0=o(n).
\]
This handles even a class of order $n$. For the global rule the
sum of deficits is nonnegative and gives the desired upper bound. For mixed
budgets~\eqref{eq:deficit} holds with $n$ in place of $m$, even when
the global deletions are distributed unevenly. The point estimates
and weighted sum from the preceding section give the additional bound
\[
      \prod_i\left(\frac{C(1+b)}{\sqrt{m_i y(1-y)}}\right)^{m_i}.
\]
Since $\sum_i m_i\log(m_i/m)\ge0$ by convexity, taking the better of
this and one costs at least $nJ-O(n)$ in the exponent.

For the local rule use~\eqref{eq:fourier} on classes of size at least
$m/\sqrt t$. The rest have total size at most $n/\sqrt t$.
Their contribution to the required lower bound on the cost is
$O(n\log t/\sqrt t)=o(n)$, so on them just bound the weighted
expectation by one. On the larger classes the Fourier errors sum to
$o(n)$ uniformly. Their sum of $m_i\log(m_i/m)$ is still nonnegative.
The same geometric sum as before therefore costs at least
$nA_\Lo(m)-o(n)$.
Let $Z(q)$ count maps that work in at least one graph of $\mg$ for
the rule in question. Summing over maps gives
\begin{equation}\label{eq:first}
    \log\EE Z(q)\le n(\log q-B(m)+o(1))
\end{equation}
for pure rules, with $O(1)$ instead of $o(1)$ for mixed budgets.
This proves the required upper estimates on the counts. For a single
$m$-set the corresponding upper estimates apply without the auxiliary
cap. Here the cleaning cost is at most $\xi_np\binom m2=o(m)$.
Since $\log\binom nm=m(\log(n/m)+1+o(1))$, they also prove the
upper bounds on the largest sets whenever the cost exceeds
$\log(n/m)+1$ by any fixed positive amount for a pure rule,
or by a sufficiently large constant for the mixed rule. Any larger set of bounded
average degree has such an $m$-subset by averaging. For a mixed split
on a larger set, restrict the local part and choose an $m$-set on which
the global part has at most $mb/2$ edges, again by averaging.

\subsection{Two tests on one row}

We now use integer $m$ and the capped events from Lemma~\ref{le:cost}.
Take two replicas on the same $m$ vertices. They share the edge
variables within each cell of a given partition of the vertices,
with all other variables independent. Write $h_i$ for cell sizes,
$P_2$ for joint success probability and
\[
            u=\frac{\sum_i\binom{h_i}2}{\binom m2},
            \qquad f(u)=\frac{2u}{1+u}.
\]
Here are three bounds for $P_2/P^2$. All estimates are uniform over
the partition of the row.

First the conditional probability of success is maximal at empty
shared cells, by monotonicity. Its mean is $P$ and the empty
configuration has probability $(1-p)^{\sum\binom{h_i}2}$. Thus
\begin{equation}\label{eq:smallrow}
          \log(P_2/P^2)\le-\log(1-p)\sum_i\binom{h_i}2 .
\end{equation}
Second, success implies each replica has at most $mt/2$ edges. Use
Lemma~\ref{le:overlap} for the edge counts with
$M=\binom m2$, $T=mt/2$, $E_0=0$, $\psi(v)=\log(1-p+p\ee^{-v})$
and $z=\theta_m$. The transform hypothesis is an equality by independence
of the underlying variables. Since
$\psi(\theta_m)+y_m\theta_m=-\KL(y_m\Vert p)$, the rate is $mI(m)$.
Thus $\log P_2\le -2mI(m)/(1+u)$. By Lemma~\ref{le:cost},
\begin{equation}\label{eq:middlerow}
              \log(P_2/P^2)\le m f(u)I(m)+O(m\log L).
\end{equation}

Third, suppose one cell has order $h\ge(1-\eta)m$, where $\eta>0$
is a sufficiently small fixed constant. Conditional on the entire
first replica, each vertex outside this cell has an independent
$\operatorname{Bin}(h,p)$ number of neighbours in it in the second
replica. These counts are independent across the outside vertices.
The degree cap in every rule is at most $t+t^{2/3}$. For small enough
$\eta$, the negative log probability of satisfying this cap for each
count is at least $3L/2$, since the binomial rate at $h=m$ divided
by $L$ tends to $2$ and the limiting rate is continuous in $h/m$.
Thus
\begin{equation}\label{eq:largerow}
        \log(P_2/P^2)\le -\log P-\tfrac32 L(m-h).
\end{equation}
In particular this retains the full one-class constant near perfect
overlap.

\subsection{The second moment for balanced partitions}

\begin{lem}[Balanced partitions]\label{le:balanced}
Let $q$ be integral with $\log q\sim L$, $N=qm\sim n$, and suppose
\begin{equation}\label{eq:balancegap}
              -\log P\le m(\log q-3\epsilon)
\end{equation}
for a fixed $\epsilon>0$. Let $Z^*$ count all ordered partitions
of $[N]$ into $q$ classes of size $m$ satisfying the one-class event
in every class. Then
\begin{equation}\label{eq:second}
         \log\frac{\EE (Z^*)^2}{(\EE Z^*)^2}=o(n/L^{10}).
\end{equation}

\end{lem}
\begin{proof}
Given two ordered partitions, let $h_{ij}$ be their intersection sizes.
Condition on the edges within all cells. The remaining edge variables
tested by the rows and columns are disjoint. If their conditional
success probabilities are $F_i,G_j$, then the joint probability is
$\EE[\prod_i F_i\prod_j G_j]$. Different rows use disjoint cell
variables, as do different columns. Cauchy--Schwarz bounds the ratio
of the joint probability to $P^{2q}$ by
\[
      \prod_i(\EE F_i^2/P^2)^{1/2}
        \prod_j(\EE G_j^2/P^2)^{1/2}.
\]
Each numerator is a two-replica probability of the preceding type.

Fix a small constant $\delta>0$ with $\delta<1-\eta$.
Call a cell large if $h\ge\delta m$, medium if
$h\ge2$ and $m/L^{14}<h<\delta m$, and small otherwise. Give a cell
a nonnegative weight
\[
  W(h)=
  \begin{cases}
     -\log[\binom mh(m)_h(\ee/N)^h]-\epsilon h & \text{if large},\\
     Lh/4 & \text{if medium},\\
     0 & \text{if small}.
  \end{cases}
\]
Here $(a)_h=a(a-1)\cdots(a-h+1)$. For large cells Stirling's formula
gives, with $x=h/m$ and $H(x)=-x\log x-(1-x)\log(1-x)$,
\begin{equation}\label{eq:cell}
 W(h)=h(\log q-\epsilon)
     -m[H(x)-(1-x)\log(1-x)]+O(\log m)
\end{equation}
with $0\log0=0$. In particular these weights are positive for large $n$.

For each row we claim
\begin{equation}\label{eq:rowbound}
     \log(P_2/P^2)\le\sum_i W(h_i)+O(m/L^{13}).
\end{equation}
If there are no large cells,~\eqref{eq:smallrow} gives this at once
by taking $\delta$ small enough, since $pm=O(L)$. If there is a cell
of size at least $(1-\eta)m$, combine~\eqref{eq:largerow},
\eqref{eq:balancegap} and~\eqref{eq:cell}. For $x\to1$ the bracket in
\eqref{eq:cell} is $o(1)$ and the fixed slack suffices. For $1-x$
bounded below the gain $(3L/2-\log q)(m-h)$ dominates every $O(m)$
loss. These two possibilities suffice by subsequences.

In the remaining case let $X,Y$ be the fractions of the row in large
and medium cells. Then $X\ge\delta$ and
\[
 u\le \min(X^2,(1-\eta)X)+\delta Y+L^{-14},
\]
using $(h)_2/(m)_2\le(h/m)^2$ and dropping singleton cells, whose
contribution to $u$ is zero even if $m/L^{14}<1$. Since $f$ is increasing and
$2$-Lipschitz and $f(x^2)<x$ for $0<x<1$, compactness gives
$f(u)\le X-c_1+2\delta Y+2L^{-14}$ for some $c_1>0$ depending
on $\delta,\eta$. Taking $2\delta<1/4$,~\eqref{eq:middlerow}
and $I(m)\sim L$ prove~\eqref{eq:rowbound} in this case too.
The same estimate holds on columns. The log ratio for the two
partitions is thus at most $\sum_{ij}W(h_{ij})+O(n/L^{13})$.

Fix the first partition and take the second uniformly among balanced
ordered partitions. Specify distinct cells of sizes $h$ with total
size $w$. Assign disjoint points of each row to them, with a total of
$d_j$ prescribed labels in column $j$. The probability of respecting
all these labels is
\[
 \frac{\prod_j(m)_{d_j}}{(N)_w}
      \le \prod_{\rm specified\ cells}(m)_h(\ee/N)^h,
\]
since $(N)_w\ge(N/\ee)^w$ and consecutive sampling without replacement
only reduces the factors for subsequent cells. There are at most
$\prod\binom mh$ choices of the points. Expand the product of
$1+(\exp W(h_{ij})-1)$ over cells and drop compatibility constraints
after this probability bound. The log of the expected product is at most
\[
 q^2\sum_{h:\,W(h)>0}\binom mh(m)_h(\ee/N)^h\exp W(h).
\]
Large cells contribute at most $q^2\sum_{h\ge\delta m}e^{-\epsilon h}=o(1)$
because $m/L\to\infty$. For medium cells each summand before the
factor $q^2$ is at most
$(\ee^2 L^{14}\exp(L/4)/q)^h$. Starting at $h=2$, their total
including $q^2$ is at most $\exp((1/2+o(1))L)=o(n/L^{10})$.
Averaging the two-partition ratio proves~\eqref{eq:second}. Retaining
$(m)_h$ in this step avoids a constant loss at $h=m$.
\end{proof}

\subsection{Transferring the count to the whole graph}

\begin{proof}[Proofs of Theorems~\ref{th:precise} and~\ref{th:mix} for colourings]
Let $q$ be as in Theorem~\ref{th:precise}, on the positive side of the
gap. Reserve $\lceil q/L^2\rceil$ colours and use
$q_0=q-\lceil q/L^2\rceil$, $m'=\lceil n/q_0\rceil$,
$q'=\lfloor n/m'\rfloor\le q_0$ and $N=q'm'$.
The difference $p|m'-n/q|=O(1/L+p)=o(1)$, so the cost changes by
$o(1)$. The classes on $[N]$ consume at most their allowed share of
either budget. With these parameters~\eqref{eq:balancegap} holds
for some fixed $\epsilon>0$. Moreover by Stirling's formula
\[
  \frac1n\log\EE Z^*
   =\frac1n\log\left(\frac{N!}{(m'!)^{q'}}P^{q'}\right)
   =\log q-B(n/q)+o(1).
\]
Indeed $n-N<m'=o(n/L^5)$, $\log q'=\log q+o(1)$ and
$\log(m'+1)/m'=o(1)$. By~\eqref{eq:second} and Paley--Zygmund,
$Z^*\ge\EE Z^*/2$ with probability at least $\exp(-o(n/L^{10}))$.

Let $D_*$ be the minimum integer $j$ for which some set of $n-j$
vertices admits at least $(\EE Z^*/2)(q')^{-j}$ admissible
$q'$-colourings, with the original whole-graph deletion budgets. Here we drop the
auxiliary degree caps, keep the total budget $\lfloor nt/2\rfloor$
(or $k$ in the mixed argument) fixed on subsets, and retain the
prescribed local rule. The empty graph ensures feasibility. Expose
independent rows of edges from each vertex to its predecessors.
Changing a row changes $D_*$ by at most one. Omit its vertex also
and restrict each map, losing a factor at most $q'$ in multiplicity.
Hence $D_*\le n-N$ with probability at least $\exp(-o(n/L^{10}))$
implies $\EE D_*\le n-N+o(n/L^5)$ by bounded differences.
A second application gives $D_*\le n-N+n/L^5$ whp.

It follows that $D_*\le 2n/L^5$ whp. Every set of at most $2n/L^5$
vertices then needs only $O(1+d/L^5)$ colours even for proper colouring,
whp. Indeed for $1\le u\le 2n/L^5$ and $D=C d/L^5$, the probability
some $u$-set has average degree at least $D$ is bounded by
\[
     \left[\frac{\ee n}{u}(\ee up/D)^{D/2}\right]^u .
\]
With $x=2n/(uL^5)\ge1$ the bracket is at most
$\ee L^5 x(2\ee/(Cx))^{D/2}$, uniformly $o(1)$ for large fixed $C$.
Sum and apply reverse greedy colouring in each such induced graph.
The reserve exceeds this number of colours. Using it only on the
omitted set extends all the surviving colourings distinctly.
Since $D_*\log q'=o(n)$, this proves the lower bound
in~\eqref{eq:entropy}. Equation~\eqref{eq:first} and Markov's
inequality give the upper bound.

For the mixed rule the same construction works whenever
$\log q-I(n/q)-J$ exceeds a sufficiently large constant.
The first moment gives failure below a sufficiently negative constant.
For the pure rules take integer $q$ on either side of the root in
\eqref{eq:roots} with $z=0$, with any small fixed positive or negative
gap in the cost. Changing $q$ by one changes the gap by $O(L/q)=o(1)$
there. By monotonicity in the number of colours and~\eqref{eq:slope}
this proves the asserted precision for $n/\chi_j$. The same argument
with constant error and $\log q=L-\log L+O(1)$ gives
the colouring assertion of Theorem~\ref{th:mix}.
\end{proof}

\subsection{A largest single set}

\begin{proof}[Proof of the set assertions]

For either pure rule take $pm\sim c_\sigma L$ and
$\cost_j(m)\le\log(n/m)+1-3\epsilon$. Let $X$ count admissible
$m$-sets using the one-class event. For two uniform $m$-sets let $H$
be the size of their intersection. The second moment ratio is
$\EE[P_2(H)/P^2]$, where the only nonsingleton shared cell has
order $H$ if $H\ge2$.

For $h\le m/L^6$ the log ratio from~\eqref{eq:smallrow} is
$O(h/L^5)$. Its exponential moment is at most
$\exp(O(m^2/(nL^5)))$, since expanding the membership indicators gives
$\EE e^{vH}\le(1+(m/n)(e^v-1))^m$ for $v\ge0$.
For $m/L^6<h<\delta m$ use
$\PP(H=h)\le(\ee m^2/(nh))^h$ and~\eqref{eq:smallrow}.
The total is $o(1)$ since $\log(n/m)\sim L$ and $\delta$ is small.
For $\delta m\le h\le(1-\eta)m$, use~\eqref{eq:middlerow} and
$f((h/m)^2)<h/m$ with uniform slack to obtain $o(1)$ again.
Finally, for $h\ge(1-\eta)m$ use
\begin{align*}
   \PP(H=h)&\le\binom mh\frac{(m)_h}{(n)_h}\\
    &\le\exp\big(-h(\log(n/m)+1)
       +m[H_2(x)-(1-x)\log(1-x)]+o(m)\big),
\end{align*}
where $x=h/m$, $H_2$ is the binary entropy function and $m=o(n)$.
Combine with~\eqref{eq:largerow}. Just as for a nearly full cell,
$h/m\to1$ uses the fixed slack and the range away from one uses
the gain $(3L/2-\log(n/m)-1)(m-h)$. The sum is $o(1)$.

Consequently $\EE X^2/(\EE X)^2\le\exp(O(m^2/(nL^5)))+o(1)$.
When $m^2/(nL^2)$ is bounded, $X>0$ whp.
When it diverges, the probability of $X>0$ is at least
$\exp(-o(m^2/(nL^2)))$. Apply bounded differences to the largest
order of a set satisfying a \emph{fixed} budget. Use the local
maximum degree $t$ or the total edge cap $\lfloor mt/2\rfloor$,
respectively. For either fixed budget this order changes by at most
one per vertex exposure, so it is at least $m-o(m/L)$ whp.
For the global rule this last step needs a small reserve in the
average degree. In the lower-bound construction replace $t$ by
$t-\epsilon'$ for sufficiently small fixed $\epsilon'>0$.
The fixed edge cap is then $\lfloor m(t-\epsilon')/2\rfloor$.
The slack remains positive by $\partial I/\partial t=-\theta_m/2$.
As $t=O(L)$, the loss of $o(m/L)$ vertices now still gives average
degree at most $t$. This argument works on subsequences of either
kind, and hence on the full sequence. Letting the slack decrease
to zero and using~\eqref{eq:slope} proves the set assertion of Theorem~\ref{th:precise}.

For the mixed rule the same second moment estimates apply with a
sufficiently large constant slack in
$I(m)+J\le\log(n/m)+1-C$. Indeed~\eqref{eq:smallrow} only needs
monotonicity, \eqref{eq:middlerow} uses the edge budget and the
$O(m\log L)$ error, and~\eqref{eq:largerow} uses the auxiliary cap
and the lower bound on $P$. If $b\ge1$, construct sets using $a$
and $b-1/2$. The costs $I$ and $J$ change by $O(1)$, absorbed by
choosing $C$ large. For concentration keep $a$ and
$\lfloor m(b-1/2)/2\rfloor$ fixed and drop the auxiliary cap.
Losing $o(m/L)$ vertices permits the original proportional budget
since $b=O(L)$. If $0\le b<1$, use the local set at level $a$
instead. Its cost differs from $I(m)+J$ by $O(1)$. In either case
the first moment above supplies the other side with constant slack.
Using~\eqref{eq:slope}, $\log(n/m)=L-\log L+O(1)$ near these
locations and monotonicity of $I$ proves~\eqref{eq:mixed}. All error
bounds with constant slack can be made uniform on compact subintervals
of $(0,\infty)$ by taking subsequences on which $t/L$ converges.
\end{proof}

\section{Further questions}

For $K_{3,3}\sqcup C_7$ the range $R=\Theta(1)$ in
Theorem~\ref{th:fs} separates two different behaviours. When a
typical block meets a bounded number of short cycles, how many of
the blocks can one retain on every large set? Even determining whether
a constant multiple of $p_*$ always suffices in this range would narrow
the gap between the two estimates.

For the edge target the present proof allows $d^{g-1}L=o(n)$.
The error from Corollary~\ref{co:clean} can already be of constant
order per vertex at the boundary. Is that cost necessary if one may
choose the erasures optimally? A separate question concerns the mixed
rule at $b\sim u\sqrt t$ for fixed $u>0$. Determining the bounded
term in~\eqref{eq:mixed} would describe how much of the local degree
penalty survives in this range.

\paragraph{Use of AI.}
Generative AI was used extensively in developing the arguments,
drafting the manuscript and checking the proofs.

\end{document}